\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\hypersetup{pdftitle={Repeated Cycles, Parity Overlap and Generic Degrees in Deligne-Lusztig Cohomology},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Repeated Cycles, Parity Overlap and Generic Degrees in Deligne--Lusztig Cohomology}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Deligne--Lusztig induction for a sequence of cycles gives
a sum over intermediate unipotent labels.
Different paths can end at the same label, even in degrees
of opposite parity.
For repeated cycles and their parabolic variants in the
classical groups we compute the multiplicities from the end
labels and express both gradings through a quotient of
generic degrees.
For signed elliptic minima we determine the growth of the
overlap between the even and odd parts and resolve it by
weight difference at and near the boundary of disjointness.
\end{abstract}

\section{Introduction}\label{intro}

Let \(G\) be a connected reductive group over
\(\overline{\mathbb F}_q\) with Frobenius endomorphism
\(F\) defining an \(\mathbb F_q\)-structure. A
Deligne--Lusztig variety prescribes a position between a
flag and its Frobenius image. The alternating sum of its
compactly supported cohomology is a virtual character of \(G^F\)
\cite{DL}. For a sequence of positions one uses a gallery,
with a last flag equal to the Frobenius image of the first
\cite{DMR}. Parabolic galleries allow a coefficient from a
Levi subgroup, and the contracted products of Digne and
Michel \cite{PDM} turn a sequence of such inductions into
a sum over intermediate representations. We ask when the
two end labels determine the cohomological degree, how to
calculate the multiplicity directly from those labels, and
how extensively different degrees can overlap when the
cycle sizes vary.

The link between cohomological degrees and character degrees
is suggested by the theory of generic blocks
\cite{BMM,BM97}. The generic degree of a unipotent character
is the polynomial giving its dimension as a function of the
field size. Craven \cite[Definition~1.2 and
Conjecture~1.3]{CravenII} proposed an ordinary cohomological
degree obtained by counting arguments of roots, with a
subtraction for a cuspidal source. His computations for
cyclic defect include unitary hooks and signed cohooks
\cite[\S\S11.2--11.4]{CravenII}. For the earlier arithmetic
see \cite[proof of Proposition~9.2, Proposition~11.2 and
\S11.2]{CravenI}. Digne and Michel \cite[\S9]{PDM}
formulated corresponding predictions for parabolic varieties.
B.~Zhang \cite[Theorem~85.1(iii), Proposition~89.1
and \S90.2]{BZhang} studies degree calculations for
ordinary flags and the role of signed generic degrees.
In the relative calculation below the local polynomial
contains a factor over an extension field, and this factor
changes both gradings.

For split linear groups the one-cycle computation is due
to Dudas \cite{DudasQuotient,DudasGL}, using the full twist
theorem of Bonnaf\'e, Dudas and Rouquier \cite{BDR}.
For unitary groups and the other classical types we use
the concentration theorem of \cite{ZConcentration} and
the explicit one-step degrees of \cite{ZDegrees}. These
results start from the character formulas in
\cite{LSunitary,MalleAsai,LTT,LusChars} and control
individual cohomology groups. In particular the one-step
multiplicity is one for each allowed pair. A block of
repeated cycles can have larger multiplicities. We compute
them with skew tableaux and symmetric functions
\cite{JamesKerber,Macdonald,FH}, taking account of the
two distinct labels exchanged by the graph automorphism in
split even orthogonal type. For the relevant branching
rules see \cite{GeckMalle,DVV}. The case of a fourth
root of the full twist in split \(D_4\) was computed in
\cite[Theorem~12.4]{DMEnd}.

Disjointness means that two cohomology groups have no
common irreducible constituent. For periodic braids, Eteve
\cite[Theorems~1.0.7--1.0.9 and~3.5.2]{Eteve} proves
disjointness for suitable representatives. For elliptic
minima in the signed types the complete criterion is
\cite[Theorem~1.1]{ZDisjoint}. The positive classes
of Lusztig \cite{LusPos} furnish a useful test for the
failure of disjointness. Their classification
\cite{ZClass} and the arithmetic of positive partitions
\cite{ZPart} give examples in arbitrarily high rank.
The weight-graded Euler character of \cite{DMR} detects
cancellation between different weights but can miss two
copies of the same weight in opposite parities. We keep
the multiplicities before taking the alternating sum.
The calculation uses the operators for adding and removing
ribbons \cite{vLeeuwen,FominStanton} and their two-row
versions. For example, for the four negative cycles of
lengths \(1,1,1,3\) in type \(C_6\) we find two copies of
a label in degree \(21\) and one in degree \(20\), all of
weight \(14\).

We give the conventions for the main result. Over
\(K=\overline{\mathbb Q}_\ell\), \(\ell\nmid q\), a
unipotent representation is an irreducible constituent
detected by an ordinary Deligne--Lusztig character with
trivial torus coefficient. The bidegree \((i,j)\) denotes
compact degree \(i\) and weight \(j\), so a common field
power \((F^e)^*\) has eigenvalues of absolute value
\(q^{ej/2}\). All source and target labels are irreducible
unipotent representations. The auxiliary tori have trivial
character.
Use a fixed cycle size \(b\ge1\) from inner size \(m\ge0\)
and repeat the step \(r\ge1\) times. We use the following
words, with new inner size at each step. A simple letter
\(s_i\) exchanges coordinates \(i,i+1\). The letter \(t_1\)
negates the first coordinate. An empty string is the identity.
A positive word retains all letters in a power, modulo the
braid relations. The full twist \(\pi_h\) at size \(h\)
is the square of a reduced lift of the longest element.
\begin{itemize}
\item In \(B,C\) use
\(v=(s_{m+b-1}\cdots s_1)t_1(s_1\cdots s_m)\).
In \(D,{}^2D\) use \(t_1v\) for \(m>0\) and \(vt_1\)
for \(m=0\), combining sign changes with the fork generator
\(t_1s_1t_1\) or cancelling adjacent ones. The inner
coordinates come first. Each even orthogonal step
interchanges the two forms, starting with the split
convention at rank zero.
\item In type \(A\) let \(p=\lceil b/2\rceil\). The inner
interval is \([p+1,p+m]\). Put
\(v=(s_1\cdots s_{m+p-1})(s_{m+b-1}\cdots s_p)\).
For \(\mathrm{GL}\) take \(v\) at \(b\ge2\) and
\(\pi_{m+1}\pi_m^{-1}\) at \(b=1\).
For \(\mathrm{GU}\) take the first parenthesis alone
when \(b\) is odd, \(v\) when \(4\mid b\), and \(v^2\)
when \(b\equiv2\bmod4\). In unitary type at \(b=2\) one may
also take the empty word. Keep the same choice in all
repetitions.
\end{itemize}
For the parabolic variant interleave the \(r\) cycles as
in Section~\ref{transfer:section}. Coordinates at the
same stage of the cycles form \(b\) moving blocks of
size \(r\). Remove the internal half twists, the reduced
lifts of the order reversals in those blocks. The return
group on a moving block is
\(H=\mathrm{GU}_r(q^b)\) for signed or odd unitary cycles
and \(\mathrm{GL}_r(q^b)\) otherwise. The parabolic
coefficient includes a unipotent label \(\nu\) on \(H\).

Let \(P_\mu,P_\lambda\) be the generic degrees of source
and target. For the repeated word put \(P=P_\lambda/P_\mu\).
For the parabolic word divide this quotient also by
\(P_\nu^H(X^b)\), with \(P_\nu^H\) in its own field variable.
Let \(a(P)\) be the order at zero, \(A(P)\) the numerator
degree minus the denominator degree, and \(m_\xi(P)\) the
order at \(\xi\), negative for a pole. Use
\[
 \pi_t(P)=t(a(P)+A(P))+\tfrac12 m_1(P)
    +\sum_{0<s\le t}m_{\exp(2\pi\mathrm i s)}(P),
\]
summing the nonzero contributions on every turn. Take
\(t=1/(2b)\) for signed and odd unitary cycles, \(1/b\)
for split linear cycles and unitary cycle lengths divisible by
four, \(2/b\) for a unitary square, and zero for the
identity choice.

In the signed groups an elliptic class is specified by
cycles with negative sign product, using the coset of
the diagram action in twisted type. A minimum is a
representative of least Coxeter length. For its ordinary
gallery, let \(E_\rho,O_\rho\) count copies of \(\rho\)
in even and odd degrees. Put
\(\mathcal D_\delta(A)=4\sum_\rho E_\rho O_\rho\) for
a list \(A\) of cycle sizes, with \(\delta=1\) in \(B,C\)
and \(\delta=0\) in \(D,{}^2D\). The parity of the
number of cycles specifies the form in the latter case.

\begin{theorem}\label{mainC}
For every prime power \(q\) the following conclusions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a block of equal cycles, either with the elementary
words or after removing the internal half twists, consider
the relative word before inserting any further local galleries.
A nonzero
multiplicity space between fixed labels has a single bidegree.
For the relative word of length \(L\) it is given by
\[
                 2L-i=\pi_t(P),\qquad
                 2L-j=2t(a(P)+A(P)).
\]
Theorems~\ref{rnr:block} and~\ref{rnr:cable} compute
the multiplicities from the end labels by skew tableaux
and Schur functions, with a character formula when both
even orthogonal symbols have equal rows.
\item For a nonempty list \(A=(a_1\le\cdots\le a_s)\)
of total size \(m\), append \(r\) copies of \(b>a_s\).
Set \(p=(2b)^r r!\), \(h=r^2(r-1)!(2b)^{r-1}\),
\(\kappa_\delta=2^{1-\delta}\) and
\(c_\delta=2^s a_1\) for odd \(s\), \(2^s\delta\)
for even \(s\). Then
\[
 \mathcal D_\delta(A,b^r)-p\,\mathcal D_\delta(A)
 \begin{cases}
   =0&m<b,\\
   =h c_\delta^2/\kappa_\delta&m=b,\\
   >0&m>b .
 \end{cases}
\]
When \(0<m-b<a_1\) the increment is
\(2(m-b)4^s h/\kappa_\delta\). For \(0\le m-b<a_1\),
Theorem~\ref{shellII:both} gives the contribution of every
weight difference, including zero.
\end{enumerate}
\end{theorem}

Section~\ref{prelim} recalls the one-cycle formulas and
the character and gallery conventions. Section~\ref{rnr:section}
gives the calculation from the two end labels.
Section~\ref{prop:section} computes the parity overlap
and its distribution by weight. Section~\ref{cab:section}
treats a cyclic permutation of equal blocks in type \(A\)
and determines when different local coefficients have
common targets. Section~\ref{transfer:section} removes
the internal half twists in arbitrary inner rank.
Section~\ref{ang:section} evaluates the generic-degree
quotient and completes the proof of Theorem~\ref{mainC}.

\medskip
\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were
used to assist with literature searches, proof drafting and
revision, the development of computational checks, and manuscript
preparation.
The computational methods and their verification records are
identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\noindent{\small\emph{Accompanying archive.} \texttt{Cycles\_checks.zip}.\par}
\clearpage
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Preliminary}\label{prelim}

\subsection{Relative galleries and multiplicities}\label{c:gallery}

Fix an \(F\)-stable Borel pair \(T\subset B\) in \(G\),
with \(T\) a maximal torus. Write \(\Gamma=G^F\),
\(W=N_G(T)/T\) and \(\theta\) for the Frobenius action
on the simple system. For a subset \(I\) of the simple
reflections let \(P_I=L_I U_I\) be the standard parabolic
with Levi containing \(T\) and unipotent radical \(U_I\).
Let \(W_I\) be the corresponding parabolic subgroup of
\(W\), and \(N_I\) its number of positive roots. Put
\(N_G=\dim G/B\). A coordinate interval in type \(A\)
means the simple reflections within the interval.
Products of permutations act from the rightmost factor
first. Bold letters denote positive braids, with
\(\mathbf w\) the lift of a reduced expression for \(w\).
Write \(\beta\) for the projection to \(W\) sending every
letter to its simple reflection. The length of a positive
braid counts its letters.
We use the word theorem and the embedding of the positive
monoid in the braid group \cite{GP,Paris}.

The position of flags \(gB,g'B\) is \(w\) if
\(g^{-1}g'\in B\dot wB\), using a representative
\(\dot w\) of \(w\). For parabolics one uses the shortest
element of a double coset. The gallery \(X_F(\mathbf b)\)
of a positive braid prescribes successive simple positions
in the order written and identifies the last flag with
the Frobenius image of the first. Write \(X(w)=X_F(\mathbf w)\).
The Bruhat cell coordinates identify any length-additive
string with the position of its endpoints \cite{Springer,DMR}.
For \(c\) carrying \(\theta(I)\) to \(I\) as based systems,
the lift of the parabolic variety is
\[
 \{gU_I:g^{-1}F(g)\in U_I\dot c F(U_I)\},\qquad
              F_c=\operatorname{Ad}(\dot c)F\big|_{L_I}.
\]
For a sequence of relative positions one retains the
intermediate parabolics and uses the product of the lifts.
The resulting cover \(\widetilde X_I(\mathbf c)\) has a
left \(\Gamma\)-action and a free right \(L_I^{F_c}\)-action.
Relative induction from a representation \(M\) means
\[
  \mathsf R_{\mathbf c}M=
       R\Gamma_c(\widetilde X_I(\mathbf c),K)
                         \otimes_{K L_I^{F_c}} M .
\]
We also use \(\mathsf R_c\) for a single position. We
take inverse pullbacks for the two group actions and
trivial Weil action on coefficient modules. The return
map permutes the factors of \(L_I\). On a cycle of these
factors the fixed group identifies, by projection onto
one factor, with the fixed group of the return Frobenius
there. We call this identification folding.

Use a common splitting power \(F^e\) fixing the chosen lifts
and acting trivially on the finite groups of the covers.
The weight-\(j\) part is the sum of generalized eigenspaces
of \((F^e)^*\) with absolute value \(q^{ej/2}\) under a fixed
complex embedding. Higher powers give the same weight.
For any such complex \(V\) let
\[
 P_\rho(V;z,t)=\sum_{i,j}m_{\rho,i,j}z^i t^j,\qquad
 m_{\rho,i,j}=\dim_K\operatorname{Hom}_\Gamma
       (\rho,\operatorname{Gr}^W_jH^i(V)).
\]
Use \(P_\rho(X;z,t)\) for the compact complex of a variety.
Here \(t\) is formal, independent of the fraction in the
introduction and Section~\ref{ang:section}. The relative
matrix \(P^{\rm rel}\) has rows \(\rho\), columns the
local labels \(\mu\), and entries \(P_\rho(\mathsf R_{\mathbf c}\mu;z,t)\).
For a list of positive inner words \(\mathbf h\), called
probes, write \(P^I\) for the analogous matrix of ordinary
polynomials for \(X_{F_c}(\mathbf h)\), and \(P^G\)
for the words \(\mathbf h\mathbf c\). The contracted product
\cite[Proposition~7.19 and Corollary~7.20]{PDM} gives
\begin{equation}\label{c:trans}
                  P^G=P^{\rm rel}P^I .
\end{equation}
Indeed the complex is a tensor product over a finite group
algebra. In characteristic zero this means a direct sum of
tensor products over all intermediate simple modules.
K\"unneth adds the two degrees and multiplies the eigenvalues.
The same rule applies to nested parabolics. Only unipotent
labels occur with the indicated coefficients
\cite[Corollary~7.35]{PDM}. A cyclic shift of an initial
segment applies \(F\) to that segment on the right and
transports the Levi action by the corresponding based
isomorphism \cite[Definition~7.21 and Lemmas~7.22--7.23]{PDM}.

We will use duality for these relative words. The relative
gallery and its cover are smooth of dimension the total
length \(L\). Indeed, before imposing the end condition
each new flag varies over an affine space of dimension the
step length, by the unipotent root subgroups outside the
Levi. Reversal gives smoothness over the last flag as well.
The final equation is transverse because the differential
of Frobenius is zero. The lift is a finite \'etale torsor
\cite[Lemma~7.18]{PDM}. Thus duality takes compact bidegree
\((i,j)\) to ordinary bidegree \((2L-i,2L-j)\) with the
dual labels \cite{Milne,DeligneWeilII}.

\subsection{Hecke algebras, conjugacy and the Weil action}\label{c:hecke}

We use the character inner product
\(\langle\, ,\,\rangle_\Gamma\). The Euler character
\(R_w\) of \(X(w)\) satisfies
\[
 \langle R_y,R_z\rangle_\Gamma
        =\#\{x\in W:xy=z\theta(x)\}
\]
by \cite[Theorem~6.8]{DL}. In the Hecke algebra of \(W\)
the basis \(T_w\) multiplies by concatenation in additive
length and \((T_s-u_s)(T_s+1)=0\). Parameters are constant
on conjugacy classes of simple reflections. At positive
real parameters the basis is orthogonal for the Hermitian
form \([T_1](h^*k)\) with \(T_w^*=T_{w^{-1}}\), and the
squared norms are products of positive parameters. This
follows from simple multiplication and gives a faithful
star representation by left multiplication. We use the
corresponding semisimple deformation and its compatibility
with branching \cite{GP,MathasHecke,GeckMalle}. In equal
parameter, the weight-graded Euler formula
\cite[Corollary~3.3.8(i)]{DMR} uses the product of the
\(T_s\)'s along a positive word, followed by \(\theta\).
At parameter one this gives the same Euler character as
the Weyl group product, even for a nonreduced word.

A twisted class consists of the \(xw\theta(x)^{-1}\).
Two minima in it have twisted conjugate braid lifts by
\cite[Theorems~3.1--3.2]{HN}. In fact each connecting
conjugation \(y=ax\theta(a)^{-1}\) preserves length and
one of \(ax,x\theta(a)^{-1}\) has additive length, giving
the corresponding braid identity. Twisted conjugacy
preserves the ordinary gallery cohomology with its field
action \cite[Theorem~4.1]{BDR},
\cite[Theorem~7.1]{ZConcentration}. In the braid group
on ordinary strands, \(u^D=v^D\), \(D>0\), implies
conjugacy \cite[Theorem~1.1]{Gonzalez}. For a diagram
reversal this applies after right multiplication by the
positive lift \(\Delta\) of the longest element, since
conjugation by \(\Delta\) implements the reversal.

Write \(a_\chi=a(P_\chi)\), \(A_\chi=A(P_\chi)\),
\(d_\chi=2N-A_\chi\) and \(C_\chi=d_\chi-a_\chi\), with
\(N\) the positive-root count of the group of \(\chi\).
The full twist \(\pi=\Delta^2\) multiplies the ordinary
gallery polynomial of \(\chi\) by
\(z^{2d_\chi}t^{2C_\chi}\)
\cite[Theorem~4.2]{BDR}, \cite[Theorem~7.1]{ZConcentration}.
On each weight piece of a given label the action of the
field power on ordinary galleries is scalar, a root of unity
times the corresponding power of \(q^{e/2}\)
\cite[Corollary~3.3.4]{DMR},
\cite[Theorem~5.1]{ZConcentration}. A central quotient
identifies the unipotent categories and their relative
inductions, respecting a common power of Frobenius
\cite[Proposition~3.1 and Corollary~3.2]{ZConcentration}.

\subsection{Tableaux, symbols and generic degrees}\label{c:labels}

Use the conventions of \cite{JamesKerber,Macdonald,FH}.
A partition \(\lambda\vdash n\) is a weakly decreasing
sequence of nonnegative parts with sum \(n\), with trailing
zeros suppressed. Its diagram has \(\lambda_i\) boxes in
row \(i\) and \(\lambda'_j\) in column \(j\). A box
\((i,j)\) has content \(j-i\) and hook length
\(h_{ij}=\lambda_i-j+\lambda'_j-i+1\). Put
\(n(\lambda)=\sum_i(i-1)\lambda_i\). A skew shape is a
difference of nested diagrams. A ribbon or rim hook is
a connected skew shape with no square of four boxes.
Its height is one less than its number of rows. A standard
tableau of a shape \(D\) uses \(1,\ldots,|D|\) once each,
increasing in rows and columns. Write \(f^D\) for the
number of these tableaux.

For \(k\) at least the number of parts, use the beta-set
\(S=\{\lambda_i+k-i:1\le i\le k\}\). Write \(S_{<x}\),
\(S_{>x}\) and \(S_{(x,y)}\) for its intersections with
the indicated open intervals. The entries are beads.
To add a \(b\)-hook move \(x\) to a vacant \(y=x+b\).
Reordering gives height \(\#S_{(x,y)}\) and consecutive
contents \(x-k+1,\ldots,y-k\).
The arithmetic progressions modulo \(b\) are runners.
Their sets of occupied levels, starting at level zero,
read as beta-sets give the \(b\)-quotient. Sliding every
bead toward zero on its runner to eliminate initial holes
gives the \(b\)-core.

In the symmetric functions let \(s_D,h_i,e_i,p_i\)
denote skew Schur, complete, elementary and power-sum
functions. The Schur functions \(s_\lambda\) are orthonormal
for the Hall product. Write
\(c^\lambda_{\mu_1,\ldots,\mu_j}=[s_\lambda]\prod_i s_{\mu_i}\).
These are the Littlewood--Richardson multiplicities for
induction from a Young subgroup. For two factors the
coefficient counts fillings of \(\lambda/\mu_1\) of
content \(\mu_2\), weakly increasing along rows and strictly
increasing down columns, whose reading word from right to
left and top to bottom has at least as many \(i\)'s as
\(i+1\)'s in each prefix. Multiplication by \(h_i\) or
\(e_i\) adds respectively a horizontal or vertical strip
of length \(i\) (no repeated column or row). The Kostka
number \([s_\lambda]\prod_i h_{\alpha_i}\), for a
partition \(\alpha\) of the same size, is positive exactly
if every initial sum of \(\lambda\) is at least the
corresponding sum of \(\alpha\). Write \(S^\lambda\)
for the Specht module and \(\chi_\lambda\) for its
character. The coefficient of \(s_\lambda\) in
\(\prod_i p_{\alpha_i}\) is \(\chi_\lambda(\alpha)\).
Multiplication by \(p_i\) adds an \(i\)-hook with sign
\((-1)^{\rm height}\). The skew Schur function
\(s_{\beta/\alpha}\) is adjoint to multiplication by
\(s_\alpha\) applied to \(s_\beta\). In particular
\(f^D\) is its dimension under the Frobenius characteristic
map. The hook \(S^{(k-i,1^i)}\) is the \(i\)-th exterior
power of the reflection representation of \(S_k\), and
\(S^\nu\) has multiplicity \(s_\nu(1^d)\) in
\((K^d)^{\otimes k}\) for the place permutation action
by Schur--Weyl duality \cite{FH}.

A symbol is an unordered pair of finite sets \(A,B\) of
nonnegative integers, modulo increasing every entry by
one and adjoining zero in both rows. The same shift on
one beta-set corresponds to increasing \(k\) by one.
With \(l=|A|+|B|\) the rank and defect are
\[
             \sum_{x\in A}x+\sum_{x\in B}x-
             \left\lfloor(l-1)^2/4\right\rfloor,
             \qquad \big||A|-|B|\big|.
\]
The defect is odd in \(B,C\), a multiple of four in split
\(D\) and two modulo four in twisted \(D\). Equal rows
at positive rank give two distinct labels interchanged
by the graph involution. At rank zero there is one label
\cite{LusChars,MalleAsai}. Moving an entry up by \(b\) to
a vacancy in the other row adds a \(b\)-cohook. In any
finite calculation take a common number of entries large
enough to display all moves. Taking at least the final
rank in shifts of a reduced symbol suffices, since any
bead inserted by a further shift has its destination
already occupied. For a single beta-set take at least the
final size in beads.

We record the degree products of
\cite[\S4.4]{GeckMalle}, \cite[pp.~467, 471, 476]{Carter}
and \cite[(10.2)--(10.4)]{CravenII}. Put
\(\varepsilon=1\) for split linear groups and \(-1\)
for unitary groups. For a partition of \(n\),
\[
 P_\lambda(X)=X^{n(\lambda)}
  \frac{\prod_{i=1}^n(X^i-\varepsilon^i)}
       {\prod_{(i,j)\in\lambda}(X^{h_{ij}}-\varepsilon^{h_{ij}})},
 \qquad
 (a_\lambda,A_\lambda)=(n(\lambda),\tbinom n2-n(\lambda')) .
\]

For a symbol \(Z\) of rank \(m\) with \(l\) entries, list the entries
as \(x_1,\ldots,x_l\), retaining their rows. Put
\[
 Q_h=\prod_{j=1}^h(X^{2j}-1),\qquad
 c_l=\sum_{\substack{0<i<l\\i\equiv l\bmod 2}}\binom i2 .
\]
Set \(H_m=1\) in \(B,C\) and at rank zero, and
\(H_m=X^m+1\) or \(X^m-1\) in positive rank in split or
twisted \(D\), respectively. For entries \(i,j\) set
\(\eta_{ij}=1\) in the same row and \(-1\) in different rows.
Put \(h_Z=\lfloor(l-1)/2\rfloor\) for unequal rows and
\(h_Z=l/2\) for equal rows. Each individual label has degree
\[
 2^{-h_Z}X^{-c_l}\frac{Q_m}{H_m\prod_i Q_{x_i}}
 \prod_{i<j}\bigl(X^{\max(x_i,x_j)}
                  -\eta_{ij}X^{\min(x_i,x_j)}\bigr).
\]

Both labels of an equal-row symbol of positive rank have the same exponents.

\subsection{Character conventions and branching}\label{c:char}

For an \(F\)-stable parabolic we use Harish--Chandra
induction, ordinary induction after inflation from the
Levi. Its adjoint takes \(U_I^F\)-invariants. Both are
exact. A cuspidal character has zero restriction to every
proper rational parabolic. The constituents induced from
a given cuspidal pair form its Harish--Chandra series.
The principal series uses the trivial character of a
maximally split torus. Distinct cuspidal supports give
disjoint series \cite{GeckMalle,DVV}. At the level of
Euler characters the parabolic in Lusztig induction
can be changed by the Mackey formula
\cite[Theorem~3.8]{BMackey}, \cite[\S3.2]{DVV}. This
independence is also a consequence of
\cite[Theorem~8.7.2 and Remark~3.4.8]{GRV}.
We use it only for Euler characters. In matching a lift
of Frobenius on a torus, a torus factor in the lift is
removed by Lang's surjectivity theorem
\cite{Lang} for \(x\mapsto x^{-1}F(x)\).

For a partition \(\lambda\), \(\chi_\lambda\) denotes
the character of the Specht module \(S^\lambda\).
Write \(f^\lambda=\chi_\lambda(1)\). In type \(A\) the
unipotent labels are partitions, with the row trivial and
the column Steinberg. In \(\mathrm{GU}_n(q)\) we mean the
full isometry group of a nondegenerate Hermitian form.
The torus character of a permutation \(w\) has coefficient
\(\chi_\lambda(w)\) in split type and
\((-1)^{d_\lambda}\chi_\lambda(w\omega)\) in unitary type,
where \(\omega\) is reversal
\cite{LSunitary,DVV}, \cite[Lemma~8.2]{ZConcentration}.
Consequently, for one probe per cycle type of \(w\) or
\(w\omega\), \(P^I\) in \eqref{c:trans} is invertible over
the rational function field. Its value at \((-1,1)\) is
a character table up to row signs. Thus
\begin{equation}\label{rwt:calibrate}
                       P^{\rm rel}=P^G(P^I)^{-1}.
\end{equation}
The split empty gallery and the unitary gallery of
\(\Delta\) have label \(\lambda\) with multiplicity
\(f^\lambda\) at \((0,0)\) and \((d_\lambda,C_\lambda)\),
respectively \cite[Lemma~8.2]{ZConcentration}.

In the signed groups a bipartition means an ordered pair
of partitions. The ordinary signed permutation character
of a bipartition is induced from its two Specht factors,
with the product of the coordinate signs on the second
factor. Restriction to the subgroup of even sign changes
identifies exchanged unequal pairs and splits an equal
pair into two characters in positive rank. We use the
standard branching rules of \cite{GeckMalle,MalleAsai}.
In a unipotent series with unequal cuspidal rows read
the two rows as beta-sets with longer row first. For
bipartitions of size \(j\), adjoining a
\(\mathrm{GL}_d(q)\) factor by Harish--Chandra induction
has the branching of \(W(B_j)\times S_d\) in \(W(B_{j+d})\).
For the split even orthogonal principal series use
\(W(D_j)\times S_d\) in \(W(D_{j+d})\), taking
\(W(D_0)=W(D_1)=1\). At \(j=0\) the two possible
embeddings for a maximal isotropic parabolic are graph
conjugate \cite[Proposition~4.4.29]{GeckMalle},
\cite[\S3]{MalleAsai}.

\subsection{Single cycles and the order of the coordinates}\label{c:steps}

A signed permutation sends \(e_i\) to
\(\eta_i e_{\sigma(i)}\), \(\eta_i=\pm1\). Its sign parity
is \(\prod_i\eta_i\). In type \(D\) take the even-sign
subgroup and use its coset obtained by multiplication
on the right by \(t_1^\epsilon\), with \(\epsilon=0,1\)
for the split and twisted forms. In \(B,C\) use the full
signed group and put \(\epsilon=0\). Each cycle of size
\(b\) and sign product \(u\) contributes \(X^b-u\) to
the characteristic polynomial. In particular the elliptic
elements (no eigenvalue one) have only negative cycles.
A signed conjugator in even orthogonal type may be corrected
to even parity by one rotation of a negative cycle. Thus
the list of lengths determines the twisted class. We use
a torus at orthogonal rank one, \(A_1\times A_1\) at rank
two and \(A_3\) at rank three. In rank \(n\) write
\(N_n=n(n-1+\delta)\) for the positive-root count in the
signed groups and \(N_n=\binom n2\) in type \(A\).

Use \(I\) for the first \(m\) coordinates in signed type.
For \(r\) copies of a negative cycle of size \(b\), choose
\(0<\phi_1<\cdots<\phi_r<\pi/(2b)\), with \(\pi\) the
real number in angles. In angular order one sorts the outer
coordinates by increasing
\begin{equation}\label{ord:sines}
 v_{j,h}=\sin(\phi_h+j\pi/b),
           \qquad 0\le j<b,\quad 1\le h\le r .
\end{equation}
With \(t_I\) the first sign change on \(I\), use
\begin{equation}\label{ord:choice}
 g_E(e_{j,h})=
 \begin{cases} e_{j+1,h}&j<b-1,\\-e_{0,h}&j=b-1,\end{cases}
 \qquad
 c=(t_I^\eta\oplus g_E)t_1^\epsilon .
\end{equation}
The inner graph exponent \(\eta\) vanishes in \(B,C\)
and at rank zero, where the inner factor is empty. In type
\(D\), \(\eta\equiv\epsilon-r\bmod 2\).
The length is \(br^2-(1-\delta)r+2mr\).
Taking the distinct cycle sizes in increasing order gives
a length-additive minimum, also if each cycle is put on
its own interval using the word in the introduction
\cite[Lemma~4.1]{ZDisjoint},
\cite[Lemma~4.1]{ZConcentration}. The relative polynomials
in the two orders agree \cite[Theorems~11.3 and~12.6]{ZConcentration}.
At a negative step the graph action on either end is
absorbed, since the simultaneous graph action intertwines
the induction and one form is twisted
\cite[proof of Theorem~11.3]{ZConcentration}.

Call a negative list separated if at every occurring size
\(b\), with \(M(b)\) the sum and \(k(b)\) the number of
strictly shorter cycles counted with multiplicity, one has
\begin{equation}\label{ord:separation}
 b>M(b)\qquad\text{or}\qquad
 \delta=0,\quad b=M(b),\quad k(b)\text{ even}.
\end{equation}
This is the disjointness criterion of
\cite[Theorem~1.1]{ZDisjoint}. For a relative block the
hypothesis is \(b>m\) or \(b=m,\ \delta=0,\ \eta=0\).
Let \(C_0=C_{2b}\wr S_r\) be the group of independent
rotations and permutations of these cycles. Take \(C=C_0\)
except in even orthogonal type with \(m=0\), where one
takes the even-sign subgroup. It acts on the inner labels
by \(\tau_a\), trivial except for elements of odd sign
parity in even orthogonal type with \(m>0\), which act
by the graph involution. That involution exchanges the
two labels at equal rows and fixes the remaining labels.
For such a separated block, different orbits have disjoint
target support, labels of the same orbit have equal graded
images, and
\begin{equation}\label{sgm:pair}
 \dim\operatorname{Hom}_\Gamma(\mathsf R_c M,\mathsf R_c N)
           =\#\{a\in C:\tau_a N=M\}.
\end{equation}
Here \(M,N\) are irreducible unipotent modules, and the
Hom can be taken on the
total cohomology after forgetting grades, since each common
target has the same degree from both inputs. These facts
follow from \cite[Theorems~10.1 and~12.2]{ZConcentration}.

Here are the individual moves without separation.
On a signed display with \(2k+\delta\) entries an
addition \(x\in A\mapsto y=x+b\notin B\) gives
\begin{equation}\label{coh:degree}
           j=2(m+y-k),\qquad
           i=j+\#A_{>x}+\#B_{>y}.
\end{equation}
Use both orders, discarding repeated targets and counting
the two labels for equal rows separately. Each resulting
label occurs once. This is \cite[Theorems~4.1 and~5.1]{ZDegrees}.
For every minimum of a signed elliptic class one starts
at rank zero and composes these matrices in weakly
increasing order of sizes
\cite[Corollaries~4.3 and~5.4]{ZDegrees}.

For \(n=m+b\) put \(p=\lceil b/2\rceil\) and
\(v=(s_1\cdots s_{m+p-1})(s_{n-1}\cdots s_p)\).
In unitary type write
\begin{equation}\label{gum:words}
 \mathbf c=
 \begin{cases}
  \mathbf s_1\cdots\mathbf s_{m+p-1}&b\text{ odd},\\
  \mathbf v&4\mid b,\\
  \mathbf v^2& b\equiv2\pmod4,\\
  1& b=2\text{ with the ordinary choice}.
 \end{cases}
\end{equation}
The inner interval is \([p+1,p+m]\). Its complement has
coordinates \(L_i=i\) and \(H_i=n+1-i\) for \(1\le i\le p\)
and \(1\le i\le b-p\), respectively. For odd \(b\)
the outer cycle of \(c\omega\) is
\((L_1,H_1,\ldots,L_{p-1},H_{p-1},L_p)\).
For even \(b=2s\), \(v\) has outer cycle
\((L_1,\ldots,L_s,H_1,\ldots,H_s)\) and the outer action
of \(v^k\omega\) is \(v^{s+k}\). On the inner interval
\(c\omega\) is reversal. The angular sorting used below
conjugates the twisted lifts by a braid on the outer
intervals. For odd \(b\) the sorted motion is a step of
angle \(\pi/b\). For \(b=2s>2\) the sorted lift of \(v\)
has additive powers through \(s\) steps of angle \(\pi/s\).
These are the sorting identities and wall counts in
\cite[\S9.4, proof of (9.11)]{ZConcentration}.
For either the signed block or a single unitary word its
fraction \(t\) in the introduction satisfies
\begin{equation}\label{rwt:power}
 (\mathbf c\theta)^D=(\pi_G\pi_I^{-1})^{Dt},
             \qquad \ell(\mathbf c)=2t(N_G-N_I),
\end{equation}
with \(D=2b\) in the signed and odd unitary cases and
\(D=b\) in the even unitary case
\cite[(12.1)]{ZConcentration}.

In unitary type one moves \(x\in S\) to a vacancy \(y=x+b\)
in the same beta-set of size \(k\). For the ordinary choice
at two take \((i,j)=(0,0)\). Otherwise set \(c=2bt\).
By \cite[Theorem~6.1]{ZDegrees}, each move gives one copy
with
\begin{equation}\label{godd:unified}
\begin{aligned}
 j&=c(m+y-k),\\
 i-j&=c\#S_{>y}+
    \sum_{\substack{0<h<b\\ x+h\in S}}
    \left(2\left\lfloor\left(\tfrac12+\tfrac c{2b}\right)h
                   \right\rfloor+1-h\right).
\end{aligned}
\end{equation}
For repeated elementary inductions in the signed or
unitary cases the fixed-word concentration used here
is \cite[Theorem~1.1]{ZConcentration}. In split linear
type we use \cite[Conjecture~1.4 and Theorem~3.1]{DudasGL}
with \cite[Theorem~4.2 and Remark~4.4]{BDR}. At \(b\ge2\)
the word is \(v\) above, \(\mathbf v^b=\pi_G\pi_I^{-1}\),
and the same moves have
\(j=2(m+y-k)\), \(i-j=2\#S_{>y}+\#S_{(x,y)}\).
The reduction at size one and the repeated case are
spelled out in Section~\ref{rnr:section}.

\subsection{Ribbons and positive classes}\label{c:positive}

On each component of the \(b\)-hook graph, the \(b\)-quotient
identifies addition of a hook with addition of one box on
one of \(b\) runners \cite[\S\S4.1--4.2]{vLeeuwen},
\cite[Theorem~1.2 and Corollary~1.5]{FominStanton}.
On an orthonormal basis of diagrams let \(U\) add a box
and \(D\) be its transpose. One has \(DU-UD=1\), since
two different diagrams have the same number of common
predecessors and successors, and the addable corners of a
diagram outnumber the removable ones by one. Independent
runners add their commutators. For \(2b\) runners the
normal ordering identity used below has its signed analogue
in \cite[Lemma~4.1]{ZPart}.

Write \(U_j\) for the alternating sum of weight-\(j\)
cohomology in an ordinary gallery. In this paragraph the
letter \(u\) is the common Hecke parameter.

In a split group a nonidentity class is positive when
the trace of \(h\mapsto T_w hT_{w^{-1}}\) at minimum
length is in \(\mathbb N[u]\), with \(0\in\mathbb N\)
\cite[\S6]{LusPos}. It is elliptic in irreducible type
\cite[Theorem~1.1(A)]{ZClass}. In \(B,C\) the triple
\(a\ge b\ge c\) is positive exactly when \(a-b\) is even
or \(a>b+c\). The positive triples with a parity overlap
have \(0<a-b\le c\) and \(a-b\) even
\cite[Theorem~1.1(A)]{ZPart}, \cite[Corollary~7.8]{ZDisjoint}.
Also \((d^k,3,1,1,1)\) for \(d>6,\ k\ge1\) is positive in
\(B,C\) exactly for \(k=1,3\) \cite[Theorem~7.6]{ZPart}.
For \(r\ge3\) the list consisting of \((2^r-3)t\) and
the \(2^jt\), \(1\le j<r\), first has a nonzero moment
\(\sum_{x,y}(x-y)^{2a}\langle U_{2x},U_{2y}\rangle_\Gamma\)
among \(a>0\) at \(a=r-1\).
It is positive for all sufficiently large even \(t\) in
\(B,C\) and also in split \(D\) for even \(r\)
\cite[Theorem~1.1(B)]{ZPart},
\cite[Theorems~6.4, 7.1 and 7.9]{ZDisjoint}.

\subsection{Arguments of roots and the local factor}\label{c:angles}

The function in the introduction is the argument count
of Craven \cite[Definition~1.2]{CravenII}, extended by
subtraction to quotients. For a rational function \(P\)
with all nonzero zeros and poles at roots of unity, put
\begin{equation}\label{ang:craven}
 \begin{aligned}
 \phi_t(P)&=\tfrac12 m_1(P)+
     \sum_{\xi\ne0}m_\xi(P)
        \#\{s:0<s\le t,\ \exp(2\pi\mathrm i s)=\xi\},\\
 \pi_t(P)&=t\big(a(P)+A(P)\big)+\phi_t(P).
 \end{aligned}
\end{equation}
The sum runs over the finite nonzero zeros and poles.
The right endpoint is included. At \(t=0\) the same
expression is our convention for the identity word.
Orders are additive, so both functions turn products into
sums. For example, dividing by \(X^h-1\) subtracts
\(\lfloor ht\rfloor+\tfrac12\) from \(\phi_t\) for any
positive integer \(h\). This accounts for a possible pole
at the right endpoint.

Craven's degree prediction \cite[Conjecture~1.3]{CravenII}
uses ordinary cohomology and subtracts the contribution
of a cuspidal source. A \(b\)-core partition has no
removable \(b\)-hook, and a \(b\)-cocore symbol has no
removable \(b\)-cohook. For one hook from a unitary core
or one cohook from a signed cocore, see
\cite[\S\S11.2--11.4]{CravenII} and
\cite[proof of Proposition~9.2, Proposition~11.2 and
proof of Proposition~11.4]{CravenI}. For the role of
signed generic degrees in a calculation on ordinary
flags see \cite[Proposition~89.1, (89.5) and \S90.2]{BZhang}.
Here the quotient in Theorem~\ref{mainC} uses the actual
source and, for a moving block, the degree of its coefficient
in the variable \(X^b\).

\section{Degrees and multiplicities from the two end labels}
\label{rnr:section}

We first give a formula for a whole block of \(r\) cycles, with no
sum over intermediate labels or choice of a path between the end
labels.  This yields an absolute spectrum for the separated lists
of Section~\ref{c:steps}.  The same degree calculation will then
give a parabolic correction when the \(r\) corresponding strands
are taken as a single block with an arbitrary local word.

\subsection{The calculation on runners}

Write \(m\) for the inner rank, \(b\) for the cycle length
(\(d=b\) in type \(A\)), \(r\ge1\) for the number of cycles and
\(n=m+br\).  In the signed case use the angular representative
of Section~\ref{c:steps}, with no separation required, and
retain its parity conventions.  In particular the two graph
exponents in type \(D\) satisfy
\[
             \epsilon\equiv\eta+r\pmod 2,\qquad
             \eta=0\quad\text{if }m=0 .
\]
For the unitary group use \(r\) successive words of
\eqref{gum:words}, with the same choice throughout for \(b=2\).
For the split general linear group use the elementary
induction of \cite[\S1.2]{DudasGL} for \(b\ge2\), and
the relative full twist for \(b=1\). The gallery
conventions and angular orders for type \(A\) are made explicit
below.  Use the common weight convention of
Section~\ref{c:gallery}.  Auxiliary tori always have trivial
character.

Let \(S,T\) represent the source \(\mu\) and target \(\lambda\),
using a common sufficiently large number of beads.  Use one
beta-set in type \(A\), and the two rows of the symbol in the
signed case.  Write \(k\) for the size of a beta-set or for the
integer part of half the total size of a symbol.  On sites
\((x,u)\) with \(x\ge0\) and \(u\) the row, use the successor
\[
  \tau(x,u)=
  \begin{cases}
        (x+b,u)&\text{in type }A,\\
        (x+b,1-u)&\text{on a symbol with rows }0,1 .
  \end{cases}
\]
A runner is a chain of these sites, numbered by levels
\(0,1,2,\ldots\) starting at a site with \(0\le x<b\).
Thus there are \(b\) or \(2b\) runners respectively.
On a symbol choose one ordering of \(S\) and use all distinct
orderings \(\widetilde T\) of \(T\).  The signs of a pair of
equal-row labels in type \(D\) are always kept separately
as labels, and do not specify distinct orderings.

For each runner \(v\) require equal bead counts at the two
ends.  Read its occupied levels as a beta-set of a partition,
giving \(\alpha_v\) at \(S\) and \(\beta_v\) at \(\widetilde T\).
Require \(\alpha_v\subseteq\beta_v\) on each runner.  Call an
ordering satisfying these tests admissible.  In this case put
\[
  D_v=\beta_v/\alpha_v,\qquad
  f(S,\widetilde T)=r!\prod_v\frac{f^{D_v}}{|D_v|!},\qquad
  L_\nu(S,\widetilde T)
        =\left[s_\nu\right]\prod_v s_{D_v}\quad(\nu\vdash r).
\]
Here \(f^D\) counts standard tableaux of skew shape \(D\),
and \(s_D\) is the skew Schur function.  We have
\(\sum_v |D_v|=r\), by the rank difference.  Match the beads
on corresponding runners in increasing order of level.
For a bead \(p\) let \(x_p\) be its initial position, \(t_p\)
its increase in level and \(y_p=x_p+bt_p\) its final position.
In formulas with \(\tau\) the letter \(p\) itself denotes
the initial site, including its row.

The following table defines three constants.  The last one,
\(a\), counts half twists in the parabolic correction.
\[
\begin{array}{c|ccc}
 & w & c & a\\ \hline
 B,C,D,{}^2D & 2 & 1 & 1\\
 \mathrm{GL} & 2 & 2 & 2\\
 \mathrm{GU},\ b\text{ odd}&1&1&1\\
 \mathrm{GU},\ 4\mid b&2&2&2\\
 \mathrm{GU},\ b\equiv2\pmod4,\ \text{square}&4&4&4\\
 \mathrm{GU},\ b=2,\ \text{identity}&0&0&0
\end{array}
\]
The square row includes the extra choice at \(b=2\).

Order the beads by decreasing \(x_p\), breaking ties arbitrarily.
For \(p\) before \(q\), write \(l\in\mathbb Z\) for the
quotient in the following division, so that \(l=-1\)
when \(y_p=x_q\). Put
\[
         y_p-x_q=b l+h,\qquad 1\le h\le b,\qquad
         [l]_q=\min(t_q,\max(0,l)).
\]
Set
\begin{equation}\label{rnr:pair}
 A_{pq}=c[l]_q+
    \begin{cases}
       \phi_{pq}(h,l)&0\le l<t_q,\\
       0&\text{otherwise},
    \end{cases}
\end{equation}
with
\[
 \phi_{pq}(h,l)=
 \begin{cases}
  {\bf1}_{\{\tau^{t_p}p,\ \tau^l q\ \text{in the same row}\}}
                       &\text{on a symbol},\\
  1                    &\text{for }\mathrm{GL},\\
  2\left\lfloor\left(\frac12+\frac{c}{2b}\right)h
       \right\rfloor+1-h &\text{for }\mathrm{GU}.
 \end{cases}
\]
In the last two cases \(h=b\) cannot occur in the active
range \(0\le l<t_q\).

\begin{theorem}\label{rnr:block}
The relative multiplicity space from \(\mu\) to \(\lambda\)
is zero if there is no admissible ordering.  Otherwise all
its copies have the following compact cohomological degree
\(I_{\lambda\mu}\) and weight \(J_{\lambda\mu}\), computed
using any admissible ordering.
\begin{equation}\label{rnr:formula}
\begin{aligned}
 J_{\lambda\mu}
  &=w\left(r(m-k)+b\binom{r+1}{2}
       +\sum_p\left(t_px_p+b\binom{t_p}{2}\right)\right),\\
 I_{\lambda\mu}&=J_{\lambda\mu}+\sum_{p\text{ before }q}A_{pq}.
\end{aligned}
\end{equation}
The multiplicity for each individual pair of labels is
\begin{equation}\label{rnr:mult}
\begin{aligned}
 M_{\lambda\mu}
   &=
      \frac{1}{u(S)}
        \sum_{\widetilde T\ \mathrm{admissible}} f(S,\widetilde T),\\
 u(S)&=
 \begin{cases}
    2&\text{equal source rows in type }D,\text{ including rank zero},\\
    1&\text{otherwise}.
 \end{cases}
\end{aligned}
\end{equation}
These formulas are independent of \(q\).  On a sufficiently
divisible common power of Frobenius the action is scalar.
\end{theorem}

\begin{proof}
For one step from \(x\) to \(y=x+b\) the weight is
\(w(m+y-k)\).  Each other bead of position \(z\) contributes
to degree minus weight as follows.  For \(z\le x\) the
contribution is zero.  For \(z>y\) it is \(c\).  Between
these ranges use \(\phi\) with \(h=z-x\) and the two rows at
the time of the move. For the signed and unitary cases this
is \eqref{coh:degree} and \eqref{godd:unified}, respectively.
In a single beta-set the endpoint
\(y\) has to be vacant.

For the split case we specify the input from
\cite[Conjecture 1.4, Theorem 3.1 and the proof of Corollary 3.2]{DudasGL},
with its full-twist hypothesis supplied by
\cite[Theorem 4.2 and Remark 4.4]{BDR} and
Theorem~7.1 of \cite{ZConcentration}.  With \(N=m+b\), \(p=\lceil b/2\rceil\),
the inner interval is \([p+1,p+m]\) and for \(b\ge2\) the word is
\begin{equation}\label{rnr:split}
        v=(s_1\cdots s_{m+p-1})(s_{N-1}\cdots s_p).
\end{equation}
In the notation of that paper the rank parameter is \(N-1\).
Each move gives one copy of degree
\[
  2(N-1+x-\#S_{<x})-\#S_{(x,y)}
\]
and weight \(2(N+x-k)\).  Subtraction gives
\(2\#S_{>y}+\#S_{(x,y)}\), as claimed.  At \(b=1\) take
\(\pi_N\pi_m^{-1}\).  Inserting the inner full twist gives
the full twist of the larger group.  To justify the subtraction of the two shifts, let \(P_m\)
be the matrix of cohomology polynomials with rows indexed by
partitions of \(m\) and with one ordinary flag word per
cycle type as columns. It is invertible over the field of
rational functions, since specialization at \((z,t)=(-1,1)\)
gives the ordinary symmetric group character table up to
the choices of labels. Write \(R\) for the relative matrix,
\(B\) for ordinary one-box branching, and \(D_j\) for the
diagonal matrix of full-twist shifts at size \(j\). Applying
transitivity on each column and moving the large full twist
past the word gives
\[
             R D_m P_m=D_N B P_m,\qquad
             R=D_N B D_m^{-1}.
\]
Here branching uses \cite[Chapter~I, \S5]{Macdonald}
under the split type \(A\) characteristic map. The resulting
differences of the full-twist exponents give the same
single-box rule.

Indeed the new box in row \(j\), column \(l\)
has \(y-k=l-j\) and \(\#S_{>y}=j-1\).
In particular the two exponent differences are
\(2m+2(l-1)\) in degree and \(2m+2(l-j)\) in weight.
These statements include \(N=1\).

On ordered runners the moves add single boxes to the
corresponding partitions.  Thus admissibility is equivalent
to reachability and the number of ordered paths equals
\(f(S,\widetilde T)\), by shuffling the standard tableaux
of the skew shapes.  All the paths can be displayed at
one common shift.  There are finitely many ranks in question,
and the one-step rules at every label are unchanged after
sufficient shifts.  Each further shift transports the displayed
paths bijectively, adding only beads which never move.

Here are the details of passage to unordered symbols.
From unequal rows a specified arrow to an unordered target
has a unique ordered lift starting at a fixed ordering.
Indeed the multiset change determines \(x,y\), and a
nonzero difference of row lengths determines its direction
from the change of absolute defect.  If the lengths coincide,
the two shorter resulting rows would have to agree after
deletion of the same \(x\), forcing identical source rows.
From equal rows both directions give the same unordered edge
and two ordered lifts.  Each intermediate visit to equal rows
has positive rank and gives two choices of label on the
unordered path.  These choices precisely compensate for the
two possible ordered continuations.  The source label is
fixed even when its rows coincide, so at that end one must
divide by two.  At a terminal pair one counts the result
separately for each label.  This proves \eqref{rnr:mult},
including the convention at the vacuum.

For the signed and unitary groups all paths between fixed
labels give the same total degree by
\cite[Theorem~1.1]{ZConcentration}, including the repeated
unitary square at \(b=2\). In the split case
one can check the assertion by interchanging incomparable
boxes in a linear extension.  If two mobile positions have
difference \(h>0\), then \(h\ne b\), and only their mutual
contributions can change.  For \(h>b\) the sum is two in
either order.  For \(h<b\) the two successive contributions
are one and one, or zero and two.  The weights in every case
sum to the first line of \eqref{rnr:formula}, since the
successive inner ranks are \(m,m+b,\ldots,m+(r-1)b\).

For the second line move the beads to their final positions
in the chosen decreasing order.  This is legal because the
matching on each runner preserves the order.  For an ordered
pair \(p,q\), the moves of \(p\) have zero contribution from
\(q\).  During the moves of \(q\) one compares the fixed
\(y_p\) with the positions \(x_q+jb\), \(0\le j<t_q\).
The difference is greater than \(b\) exactly for \(j<l\).
Only \(j=l\) can use the intermediate rule.  In a single
beta-set, \(h=b\) at that step would put the destination
at \(y_p\), which is impossible.  This proves
\eqref{rnr:pair} and \eqref{rnr:formula}. For the signed
and unitary cases the scalar assertion follows from
\cite[Theorem~1.1(ii)]{ZConcentration}. In split linear
type, tensor the relative space with a nonzero eigenline
in an ordinary inner probe containing the source. By
\eqref{c:trans} and its tensor decomposition this is a
subspace of a single ambient weight piece for the target.
The scalar property of Section~\ref{c:hecke} on the two
ordinary galleries gives it on the relative space as
well. A common further power removes their finite phases.
\end{proof}

\begin{example}[The choice at size two]
Start with the empty partition and take two unitary steps
of size two. The paths ending at \((2,2)\) have intermediate
partitions \((2)\) and \((1,1)\). For the square word at the
first step the respective bidegrees are \((4,4)\) and \((2,0)\),
by \eqref{godd:unified}. At the second step the square
word gives respectively \((12,8)\) and \((14,12)\), so both
paths end at \((16,12)\). Two identity words instead give
\((0,0)\) on both paths. A square followed by an identity
leaves the two first-step bidegrees unchanged and distinct.
This explains why the word is fixed throughout a block.
\end{example}

\subsection{The separated signed lists}

\begin{corollary}\label{rnr:separated}
In the setting of Section~\ref{c:steps} write the distinct
lengths as \(b_1<\cdots<b_s\), with multiplicities \(r_j\).
Assume for each \(j\) that
\[
 b_j>m_j=\sum_{i<j}b_i r_i
 \quad\text{or}\quad
 \delta=0,\quad b_j=m_j,\quad \sum_{i<j}r_i\ \text{even}.
\]
Start with the single rank-zero label of multiplicity one.
In type \(D\) use graph exponents \(\sum_{i<j}r_i\) and
\(\sum_{i\le j}r_i\) modulo two on the two sides of block
\(j\).  Use \eqref{rnr:mult} and \eqref{rnr:formula} with
\((m,b,r)=(m_j,b_j,r_j)\) at this block.
For every minimum representative of the given elliptic
class, a final label \(\lambda\) occurs exactly when some
list of intermediate labels connects the vacuum to it with
all \(M_{\lambda_j\lambda_{j-1}}>0\), where
\(\lambda_s=\lambda\).  In this case its complete polynomial is
\begin{equation}\label{rnr:global}
 \left(\sum_{\text{such lists}}\prod_{j=1}^s
         M_{\lambda_j\lambda_{j-1}}\right)
        z^{\sum_j I_{\lambda_j\lambda_{j-1}}}
        t^{\sum_j J_{\lambda_j\lambda_{j-1}}}.
\end{equation}
Either exponent can be evaluated along any one such list.
In types \(B,C\) the list is unique.  In type \(D\) any
ambiguity at an intermediate rank consists exactly of the
two labels at equal rows, with both to be counted.
\end{corollary}

\begin{proof}
For \eqref{ord:choice} the factorization into the successive
angular blocks is length additive by Lemma~4.1 of \cite{ZConcentration}.
In type \(D\) the inner sign changes at each junction cancel,
leaving precisely the graph exponents displayed above.
Transitivity for actual relative induction
\cite[Proposition 7.19]{PDM} therefore gives the matrix
product, starting at rank zero.  For each fixed target the
possible sources at one block form at most one graph orbit
by Theorem~10.1 of \cite{ZConcentration}, also at the allowed equality.
For a nonempty block in type \(D\), the matrices on the two
labels of a pair have identical rows and identical columns
whenever the pair occurs on the respective side.  This follows
also from \eqref{rnr:mult} and \eqref{rnr:formula}.  Thus one
can follow the unique sequence of orbits backwards and every
intermediate pair contributes two choices with identical
bidegrees.  This proves \eqref{rnr:global}.  The twisted braid
conjugacies of Section~\ref{c:hecke} preserve the polynomial
by Theorem~7.1 of \cite{ZConcentration}.
\end{proof}

\begin{example}
For \(B_5,C_5\) take the list \((2^2,1)\).  From the vacuum
\((012,01)\), with entries written consecutively in each row,
move \(2\) to \(3\) across the rows to obtain \(S=(01,013)\)
in bidegree \((2,2)\).  To reach \(T=(15,012)\) move \(3\)
to \(5\) and \(0\) to \(2\) on distinct runners.  Only the
displayed ordering of \(T\) is admissible.  The two one-box
shapes give multiplicity two.  The two moves in the stated
order have bidegrees \((8,8)\) and \((8,6)\), giving the
final polynomial \(2z^{18}t^{16}\).
\end{example}

\begin{example}\label{rnr:exD}
In type \(D\) start with \((01,01)\) at rank zero and use
the block \(1^2\) to reach \((02,02)\).  The two ordered
paths give just one copy of each of the two split \(D_2\)
labels, of bidegree \((3,2)\).  The next length \(b=2\) is
the equality case.  With one such cycle the target \((0,024)\)
in \({}^2D_4\) has polynomial \(2z^{11}t^{10}\), since
both inner labels give the shift \((8,8)\).
With two such cycles take the equal rows \((04,04)\) in
split \(D_6\).  The relative shifts are \((8,8)\) and
\((13,12)\).  Each individual pair of a source and a target
label gives one copy, since there are two ordered paths and
the source rows coincide.  The answer for each final label
is \(2z^{24}t^{22}\).
\end{example}

\section{Propagation and the spectrum of a signed class}
\label{prop:section}

For a finite graded \(\Gamma\)-module \(H\), let \(E_\rho(H)\) and
\(O_\rho(H)\) be the multiplicities of \(\rho\) in its even and
odd parts.  Put
\[
 \mathcal D(H)=
 \dim\operatorname{End}_{\Gamma}\Bigl(\bigoplus_i H^i\Bigr)
 -\Bigl\langle \sum_i(-1)^i H^i,\sum_i(-1)^i H^i\Bigr\rangle_\Gamma .
\]
The first endomorphism algebra forgets the grading.  Semisimplicity
gives the identity
\begin{equation}\label{prop:overlap}
       \mathcal D(H)=4\sum_\rho E_\rho(H)O_\rho(H),
\end{equation}
by subtracting the squares of the differences from the squares
of the sums.  Thus \(\mathcal D\) measures the failure of parity
disjointness without distinguishing the two possible orders of
the two parities.

\begin{theorem}\label{prop:main}
Let \(b^r\) be a signed block with \(b>m\), or with
\(b=m,\ \delta=0\) and split inner group. Let \(C\)
act on the inner labels as in Section~\ref{c:steps}.
Let \(H\) be any bounded graded unipotent module on the inner group,
trivial on the auxiliary torus, and let \(H'\) be the total graded
cohomology obtained by applying \(\mathsf R_c\).  For a \(C\)-orbit
\(\mathcal O\) of inner labels put
\[
 E_{\mathcal O}=\sum_{\mu\in\mathcal O}E_\mu(H),\quad
 O_{\mathcal O}=\sum_{\mu\in\mathcal O}O_\mu(H),\quad
 s_{\mathcal O}=|\operatorname{Stab}_C(\mu)|\quad(\mu\in\mathcal O).
\]
Then
\begin{equation}\label{prop:formula}
  \mathcal D(H')=4\sum_{\mathcal O}s_{\mathcal O}
                        E_{\mathcal O}O_{\mathcal O}
     \ \ge\ \min_{\mathcal O}s_{\mathcal O}\cdot\mathcal D(H).
\end{equation}
Parity disjointness holds upstairs exactly when the support of
\(H\) in each orbit has a single parity or is empty.  Disjointness
by degree has the corresponding criterion with a single degree.
In types \(B,C\),
\(\mathcal D(H')=(2b)^r r!\,\mathcal D(H)\).
In type \(D\) or \({}^2D\) the factor in the lower bound is
at least \((2b)^r r!/2\).
\end{theorem}
\begin{proof}
For an output label \(\rho\) in the image of an orbit, put
\(n_\rho\) equal to the absolute value of the Euler
multiplicity of \(\rho\) induced from a member \(\mu\) of
that orbit. Write \((I_\rho,J_\rho)\) for its relative
bidegree. Both quantities are independent of \(\mu\)
by \cite[Theorems~10.1 and~12.2]{ZConcentration}.
When weights are retained, write \(P_\mu\)
for the polynomial of \(H\) at \(\mu\), using an indeterminate
\(z\) for degree and \(t\) for weight.  If weights are forgotten
set \(t=1\).  We have
\begin{equation}\label{prop:poly}
      P'_\rho=n_\rho z^{I_\rho}t^{J_\rho}
                         \sum_{\mu\in\mathcal O}P_\mu.
\end{equation}
This follows by applying the functor to the isotypic decomposition
degree by degree.  Images of distinct orbits are disjoint.  Also
\(\sum_{\rho\ {\rm from}\ \mathcal O}n_\rho^2=s_{\mathcal O}\)
by \eqref{sgm:pair}, so every orbit has a nonempty image.
A shift by odd degree merely exchanges the two parity counts.
Substituting in \eqref{prop:overlap} proves the equality, and
discarding the cross terms between distinct orbit members gives
the inequality.  The last two bounds follow from the description
of \(C\), since a nontrivial orbit has size two and can occur only
for a nonempty inner interval with \(C=C_0\).
\end{proof}

If the input comes from any positive inner gallery, the actual
relative factorization identifies \(H'\) with the cohomology
of the concatenated gallery.  This applies to each successive
separated outer block even when separation has already failed
inside.  For the length-additive minima constructed in
\cite[Corollaries~4.3 and~5.4]{ZDegrees}, the prefix on the
first \(m\) coordinates gives the initial cycles. The polynomial
for every other minimum follows by twisted braid conjugacy and
Theorem~7.1 of \cite{ZConcentration}.
At the next step the exponent \(\eta\) of the inner graph is
exactly the parity of the number of those cycles in type \(D\).
The current comparison is consequently the comparison in
\eqref{ord:separation}.  This explains why the equality case
is local to one cut in the list of cycle sizes.

\begin{example}\label{prop:inner}
In split type \(B\) or \(C\) consider \((b,1^l)\).
Use the \(l\) moves of size one first.  The inner word is the
longest element in rank \(l\), since the product changes all
\(l\) signs and its length is \(l^2\).  Every path to an inner
symbol \(S\) has degree \(2l^2-A_S\) and weight
\(2l^2-a_S-A_S\), by the size-one calculation in
\cite[\S4.1]{ZDegrees} and telescoping. Let \(f_S\) count those
paths.  For each cohook \(x\mapsto y=x+b\) of the symbol with
\(2k+1\) entries, the contribution to the indicated target is
\[
 f_S z^{2l^2-A_S+2l+2y-\#A_{<x}-\# B_{<y}}\,
       t^{2l^2-a_S-A_S+2(l+y-k)} .
\]
Here \(A_{<x}=\{a\in A:a<x\}\) and analogously for \(B\).
One sums all such contributions.  Thus a condition on a small
increment of \(a\), or a restriction to a particular ordinary
cuspidal series, can be imposed simply by retaining the relevant
moves.

For instance, take \(l=2\), \(b>2\), and the cuspidal
symbol \(S=(\{0,1,2\},\varnothing)\).  Starting with
\((\{0,1\},\{0\})\), move \(0\) to \(1\) on the other row
and \(1\) to \(2\) on that same destination row.  Both orders
are possible and these are the only paths, since a last unit
move into the long row can end only at \(1\) or \(2\).
The successive bidegrees are \((1,0),(4,4)\) in the first
order and \((2,2),(3,2)\) in the reverse order.
Using \(x=2\) in the final step gives
\((2b+6,2b+6)\), hence both copies have absolute bidegree
\[
                         (2b+11,2b+10).
\]
In particular the top weight of this last step does not give
the degree of the entire occurrence.
\end{example}

\begin{example}
Take any minimum with cycle sizes \(2,1,1\) in type \(B_4\).
In a row we suppress braces and commas. Starting from
\((01,012)\), two paths to one label are
\[
 \begin{array}{ccccc}
   (01,012)&\longrightarrow (012,02)&\longrightarrow (012,12)
       &\longrightarrow (02,123)&(11,6)\\
   (01,012)&\longrightarrow (012,02)&\longrightarrow (0,0123)
       &\longrightarrow (02,123)&(12,8).
 \end{array}
\]
The last column adds the bidegrees from \eqref{coh:degree}.
In the first row these are \((1,0),(3,0),(7,6)\), in the second
\((1,0),(4,4),(7,4)\). Thus the overlap is positive.
Adjoining
two negative cycles of a common length \(b>4\) gives overlap
exactly \(8b^2\) times as large, by \eqref{prop:formula}.
For the same three inner sizes in the graph coset of \(D_4\)
the overlap is zero by Corollary~\ref{rnr:separated}.
Here the inner graph fixes the labels, so adjoining the same
two cycles leaves it zero.
\end{example}

\subsection{The size of the parity overlap}
\label{border:section}

We now compute the defect \eqref{prop:overlap} of a signed
minimum as one appends a block of equal cycles. We keep the types and graph exponents of
Section~\ref{c:steps} and put
\(\kappa_\delta=2^{1-\delta}\).
For a nonempty list \(A=(a_1,\ldots,a_s)\) in increasing
order, repetitions allowed, let \(\mathcal D_\delta(A)\)
denote \(\mathcal D(H)\) for the cohomology of any minimum
with these negative cycles. In type \(D\) the graph exponent
is \(s\bmod 2\). Put \(m=\sum a_j\), take \(b>a_s\), and
write \((A,b^r)\) for the list obtained by adjoining \(r\ge1\)
copies of \(b\). Set
\[
 p=(2b)^r r!,\qquad
 h=r^2(r-1)!(2b)^{r-1},\qquad
 c_\delta(A)=
 \begin{cases}
  2^s a_1 & s\text{ odd},\\
  2^s     & s\text{ even},\ \delta=1,\\
  0       & s\text{ even},\ \delta=0.
 \end{cases}
\]

\begin{theorem}\label{border:main}
For every prime power \(q\) one has
\begin{equation}\label{border:rec}
 \mathcal D_\delta(A,b^r)-p\,\mathcal D_\delta(A)
 \begin{cases}
   =0 &m<b,\\
   =h\,c_\delta(A)^2/\kappa_\delta &m=b,\\
   >0 &m>b .
 \end{cases}
\end{equation}
In the last case the difference is at least \(h/\kappa_\delta\).
More precisely, if \(0<n=m-b<a_1\), then
\begin{equation}\label{border:near}
 \mathcal D_\delta(A,b^r)-p\,\mathcal D_\delta(A)
    =\frac{2n\,4^s h}{\kappa_\delta}.
\end{equation}
This includes every case \(m>b\) with \(s=2\), since then
\(a_1+a_2-b<a_1\). For a list of just one cycle size, with
arbitrary multiplicity, the defect is zero.
\end{theorem}

\begin{proof}
Use a common large shift and keep the two rows ordered.
Give the real vector space on ordered configurations the
orthonormal basis \(e_S\). Keep the total number of entries
fixed at \(2k+\delta\), where \(k>2(m+rb)+2\) suffices.
An operator \(U_d\) adds a cohook of size \(d\) in all
possible ways, each with coefficient one. Put
\(D_d=U_d^{\mathsf t}\) and let \(\iota\) exchange the rows.
Both operators commute with \(\iota\). Write
\[
 S_0=(\{0,\ldots,k-1+\delta\},\{0,\ldots,k-1\}),\qquad
 \Omega=
 \begin{cases}
 (e_{S_0}+e_{\iota S_0})/\sqrt2&\delta=1,\\
 e_{S_0}&\delta=0.
 \end{cases}
\]
The vector \(\Omega\) has norm one and spans the invariant
part at rank zero. Define \(f=U_{a_s}\cdots U_{a_1}\Omega\).

The length-additive factorizations of
\cite[Corollaries~4.3 and~5.4]{ZDegrees} start at rank
zero. They apply without separation, and twisted braid
conjugacy preserves the multiplicities by
Theorem~7.1 of \cite{ZConcentration}. Accordingly the squared norm
of the total vector of actual multiplicities at positive rank is
\begin{equation}\label{border:norm}
                \|f\|^2/\kappa_\delta .
\end{equation}
For \(B,C\), unequal rows give two orders and every path
lifts uniquely from each initial order. The two coefficients
are the actual multiplicity divided by \(\sqrt2\).
For \(D\), the first move from equal rows gives each order
of an unequal target once. Subsequently an unequal symbol
has the actual multiplicity in each order, and an equal
symbol has twice the common multiplicity of its two labels
in its single order. Indeed from unequal rows every edge
lifts uniquely from a fixed order. At an equal target both
orders of its predecessor contribute, and at an equal source
the two possible next orders receive the same coefficient,
corresponding to the sum over the two source labels. This
proves the assertion inductively by
\cite[Theorems~4.1 and~5.1]{ZDegrees}.
The same argument applies to \(U_b^r f\).

On all ranks needed here,
\begin{equation}\label{border:diff}
                      D_b U_b-U_b D_b=2b\,\mathrm{Id}.
\end{equation}
There are \(2b\) runners for the step \((x,u)\mapsto
(x+b,1-u)\). Their first sites are occupied and their high
tails empty. To check the first assertion, put \(N=m+rb\)
and write the absolute row difference as \(2t+\delta\).
The row lengths are \(k-t,k+t+\delta\). The minimum rank
for these lengths is \(t(t+\delta)\), obtained by taking
both rows to be initial intervals. The excess over this
minimum is the sum of the sizes of the two partitions.
A row of length \(l\) corresponding to a partition of size
\(a\) contains the initial \(l-a\) positions if \(l\ge a\).
Thus both rows contain at least
\(k-t-N+t(t+\delta)\ge k-N\ge b\) initial positions.
Along each runner
the number of upward moves exceeds the number of downward
moves by one. An up move and a down move which do not undo
one another use disjoint sites and can be interchanged.
This proves \eqref{border:diff}. Compare
\cite[Lemma~4.1, (4.1)]{ZPart} for signed ribbon moves.
Moving the \(r\) downward
operators across the \(r\) upward ones gives
\begin{equation}\label{border:normal}
 \|U_b^r f\|^2
    =\sum_{j=0}^r\binom rj^2(r-j)!(2b)^{r-j}\|D_b^j f\|^2.
\end{equation}
Indeed the \(r-j\) paired operators on the two sides may
be chosen independently and matched bijectively. Each
matching gives one term by commuting the innermost downward
operator first.

For the Euler character, Deligne--Lusztig orthogonality
\cite[Theorem~6.8]{DL} gives squared norm equal to the
Weyl group centralizer order.
For a positive-rank list with \(u_d\) cycles of size \(d\)
this is
\(\kappa_\delta^{-1}\prod_d(2d)^{u_d}u_d!\).
One can independently permute cycles of equal size and
choose a rotation of each signed orbit of size \(2d\).
In type \(D\) a single rotation has odd sign parity, so the
order is halved. The new Euler norm is therefore \(p\)
times the inner one. Subtracting the \(j=0\) term in
\eqref{border:normal} and using \eqref{border:norm} gives
\begin{equation}\label{border:positive}
 \mathcal D_\delta(A,b^r)-p\,\mathcal D_\delta(A)=
 \frac1{\kappa_\delta}
 \sum_{j=1}^r\binom rj^2(r-j)!(2b)^{r-j}\|D_b^j f\|^2 .
\end{equation}
For \(m<b\) the right side vanishes by rank. Starting with
\(\Omega\) instead of \(f\) in \eqref{border:normal} gives
the single-size assertion, by comparing the two norms
directly at the positive target rank. For \(m>b\), start
at the highest position \(x=k-1+\delta\) of the first row
of \(S_0\), moving the same entry at every step. All
destinations exceed \(x\). At the end \(x+m-b>x\) is
vacant on the opposite row, so a removal is possible.
All coefficients are nonnegative. In types \(B,C\) the
exchanged path gives a distinct ordered output since the
total row size is odd. Thus \(\|D_b f\|^2\ge1\) in all
cases, as required.

It remains to evaluate \eqref{border:positive} when
\(0\le n=m-b<a_1\). Only \(j=1\) can contribute since
\(n<b\). We compute \(D_b f\) by pairing a downward move
with the last upward one.
Let \(T_{d,\epsilon}\) sum all single moves from a site
\((x,u)\) to \((x+d,u+\epsilon)\), with the row read
modulo two and the usual occupancy conditions. We allow
\(d=0\) only for a change of row.
Thus \(T_{c,1}=U_c\) and \(T_{-B,1}=D_B\) for \(B,c>0\).
On a configuration of rank less than \(B\) we claim that
unless \(c=B\) and \(\epsilon=1\)
\begin{equation}\label{border:two}
        T_{-B,\epsilon}U_c=2T_{c-B,\epsilon+1}.
\end{equation}
We use \(c,B\le m\). For every legal net move with
destination coordinate \(z=x+c-B\), the initial
occupancy estimate gives \(z\ge k-N>c\), and hence
\(x-B=z-c>0\).
No initial downward \(B\)-move is possible by rank. After
the upward move the downward one must use either the new
entry or the new hole, leaving a legal net move.
Indeed its ends coincide only in the excluded case. Conversely, given a legal net move from
\((x,u)\) to \((x+c-B,u+1+\epsilon)\), the site
\((x+c,u+1)\) must be empty and \((x-B,u+\epsilon)\)
must be occupied. Otherwise a downward \(B\)-move was
already possible. One can therefore first move the entry
at \(x\) to \(x+c\) and then lower it, or first move the
entry at \(x-B\) to the net destination and lower the
entry at \(x\) into the hole. The rows in both realizations
are forced. This proves \eqref{border:two}.

Apply the identity for \(j=s,\ldots,2\), starting with
\(\epsilon=1\), and use \(B=a_1+\cdots+a_j-n\), \(c=a_j\).
The input rank \(a_1+\cdots+a_{j-1}\) is less than \(B\)
since \(a_j>n\), and \(B>c\) since \(a_1>n\). This gives
\[
   D_b f=2^{s-1}T_{-(a_1-n),s}\,U_{a_1}\Omega .
\]
If \(n=0\) and \(s\) is odd, \eqref{border:diff} for
\(a_1\) gives \(D_b f=2^s a_1\Omega\). If \(n=0\) and \(s\)
is even, \eqref{border:two} gives \(D_b f=2^s T_{0,1}\Omega\).
Only the extra entry of the longer row in the odd-size
vacuum can change rows without changing position. Therefore
\(T_{0,1}\Omega=\delta\Omega\), giving exactly the two cases
of \(c_\delta(A)\).

If \(n>0\), then \(0<a_1-n<a_1\), so one more application of
\eqref{border:two} yields \(D_b f=2^s T_{n,s+1}\Omega\).
The vector \(T_{n,s+1}\Omega\) has squared norm \(2n\).
Indeed the runner commutator \eqref{border:diff} works
also without switching rows, using the \(n\) runners in
each row. The transpose kills the vacuum in either case.
Substitution in \eqref{border:positive} proves both
\eqref{border:rec} and \eqref{border:near}.
\end{proof}

\begin{example}
For two shorter cycles of lengths \(2,2\), appending one
cycle of length \(3\) creates defect \(32\) in \(B_7,C_7\)
and \(16\) in \({}^2D_7\). The two inner cycles have zero
defect, and \(n=1\), \(h=1\) in \eqref{border:near}.
In terms of actual copies the two values give respectively
eight and four pairs consisting of one even and one odd
copy of the same label, by \eqref{prop:overlap}.
\end{example}

\begin{corollary}\label{border:classification}
For a signed elliptic minimum, degree disjointness and parity
disjointness are equivalent. They hold exactly when each
occurring length exceeds the sum of the shorter lengths with
multiplicity, allowing equality only in either even orthogonal form with an
even number of shorter cycles.
\end{corollary}
\begin{proof}
The criterion also follows from \cite[Theorem~1.1]{ZDisjoint}
in the ranks covered there. For a proof from the multiplicity
formula, iterate Theorem~\ref{border:main} by increasing distinct
lengths. Every positive defect stays positive, and the zero
increments are precisely those in the assertion. Under the
stated inequalities, Corollary~\ref{rnr:separated} gives
one bidegree per label. Degree disjointness implies parity
disjointness by definition.
\end{proof}

\begin{example}\label{border:singletons}
For \(b\ge2\) in \(B_{2b},C_{2b}\), take \(b\) singleton
cycles followed by one cycle of size \(b\). The defect is
\(4^b\), so the inner product of even with odd cohomology
is \(4^{b-1}\). In type \(D_{2b}\) the defect is \(4^b/2\)
for odd \(b\) in the split group and zero for even \(b\)
in the twisted group. In particular for \(B_6,C_6\) with
lengths \(3,1,1,1\), the endomorphism dimension
and the squared Euler norm are \(352\) and \(288\), since the
centralizer order is \(6\cdot 2^3\cdot3!\).
\end{example}

\begin{corollary}\label{border:triple}
For the negative cycle lengths \(a\ge b\ge c>0\) let \(E,O\)
denote the even and odd cohomology at a minimum. The entries
below give \(\langle E,O\rangle_\Gamma\).
\[
\begin{array}{lcc}
\toprule
 & B,C & {}^2D\\
\midrule
a=b\ \text{or}\ a>b+c &0&0\\
a=b+c                 &4&0\\
b<a<b+c               &8(b+c-a)&4(b+c-a)\\
\bottomrule
\end{array}
\]
In particular the positive triples in \(B,C\) with nonzero
overlap are precisely those with \(0<a-b\le c\) and
\(a-b\) even.
\end{corollary}
\begin{proof}
The inner pair has zero defect. If \(a=b\), group all copies
of the largest part in one block. Otherwise take \(A=(c,b)\)
in Theorem~\ref{border:main}, with outer size \(a\) and
multiplicity one. At equality \(c_\delta(A)=4\delta\), and
at strict excess \(0<b+c-a<c\). Divide the defect by four
using \eqref{prop:overlap}. The assertion on positivity is
\cite[Theorem~1.1(A)]{ZPart} applied to the table. The
criterion for positive triples with nonzero overlap is also
\cite[Corollary~7.8]{ZDisjoint}. Here the table gives the
multiplicity of the overlap.
\end{proof}

\begin{example}[Size and order of detection]\label{border:late}
In split \(B,C\) take \(r\ge3\), or in split \(D\) take
even \(r\ge4\). We use the family of
\cite[Theorem~7.9]{ZDisjoint}. For a positive integer \(t\) take the
length \((2^r-3)t\) and the \(r-1\) lengths \(2^jt\)
for \(1\le j<r\).
The shorter lengths are separated. Their sum exceeds the
largest length by \(t\), less than the smallest length.
By \eqref{border:near} one obtains
\[
                  \langle E,O\rangle_\Gamma
                     =\frac{4^{r-1}}{2\kappa_\delta}\,t .
\]
This quantity can therefore grow unboundedly even when
detection by the weighted Euler character requires moments
of high order. Indeed write \(U_j\) for the alternating
character at weight \(j\) and use the moments
\(\sum_{x,y}(x-y)^{2l}\langle U_{2x},U_{2y}\rangle_\Gamma\).
By \cite[Theorems~6.4 and~7.1]{ZDisjoint}, the first nonzero
one with \(l>0\) has \(l=r-1\), since deleting any shorter
part removes the excess. For all sufficiently large even
\(t\) these are positive conjugacy classes in the sense of
\cite[\S6]{LusPos}, by \cite[Theorem~1.1(B)]{ZPart}.
\end{example}

\subsection{The overlap at each weight difference}
\label{shellII:section}

The defect in \eqref{prop:overlap} counts pairs of copies
of an irreducible character. We refine it by retaining
the difference between their weights. For a signed elliptic
minimum with list \(A\) write \(M_{\rho,i,x}\) for the
multiplicity of \(\rho\) in degree \(i\) and weight \(2x\).
These are all the weights by the signed degree formulas.
Define two Laurent polynomials, for \(\sigma=+1,-1\), by
\[
 \Phi_A^\sigma(u)=
   \sum_{\rho,i,i',x,y}\sigma^{i+i'}M_{\rho,i,x}
                     M_{\rho,i',y}\,u^{x-y}.
\]
Thus \(\Phi_A^+(1)\) is the dimension of the ungraded
endomorphism algebra and \(\Phi_A^-(1)\) is the squared
Euler norm. The coefficient of \(u^k\) in
\((\Phi_A^+-\Phi_A^-)/2\) counts ordered pairs of opposite
parities and weight difference \(2k\) with the same label.

Use the notation of Theorem~\ref{border:main}, writing
\(c_\nu=a_{s+1-\nu}\), \(l=s-1\) and
\(e_\nu=b-\sum_{\mu<\nu}c_\mu+(\nu-2)c_\nu\).
Set
\[
 B_e^\sigma(u)=2+\sigma(u^e+u^{-e}),\qquad
 C_{c,l}(u)=\left(\sum_{a=0}^{c-1}u^{al}\right)
            \left(\sum_{a=0}^{c-1}u^{-al}\right).
\]

\begin{theorem}\label{shellII:both}
If \(m<b\) then \(\Phi_{(A,b^r)}^\sigma=p\Phi_A^\sigma\).
For \(0\le n=m-b<a_1\) one has
\begin{equation}\label{shellII:answer}
\begin{split}
 \frac{\kappa_\delta}{h}
  \big(\Phi_{(A,b^r)}^\sigma-p\Phi_A^\sigma\big)
={}&\prod_{\nu=1}^{s-1} B_{e_\nu}^\sigma(u)\\
  &{}\times
   \begin{cases}
     2n B_{e_s}^\sigma(u) & n>0,\\
     \delta B_{e_s}^\sigma(u)& n=0,\ s\text{ even},\\
     B_{\delta l}^+(u) C_{c_s,l}(u)&n=0,\ s\text{ odd}.
   \end{cases}
\end{split}
\end{equation}
No separation hypothesis on \(A\) is needed.
\end{theorem}

\begin{proof}

The minus sign gives the specialization \(P_A(u,u^{-1})\)
of the signed weight pairing in
\cite[Propositions~6.3 and~7.2]{ZDisjoint}, by grouping
the alternating characters by their weights. We prove
the two formulas together, including the low orthogonal
ranks. In particular the minus formula is a second
derivation of that specialization.

Take \(|u|=1\) and complexify the space of ordered
configurations of Theorem~\ref{border:main}. Order all
sites by row, then by increasing coordinate. For
\(\sigma=+1\) keep the ordinary moves. For \(\sigma=-1\)
multiply each upward cohook by \((-1)^i\) from
\eqref{coh:degree}. This sign is
\[
 (-1)^{1-\delta+\# A_{<x}+\# B_{<y}}
\]
for departure row \(A\) and arrival row \(B\).
It is independent of the ordering of a symbol when the
move is carried along by row exchange. Thus the norm
comparison in \eqref{border:norm} works for both signs
before any change of basis.

For the minus sign conjugate by the diagonal isometry
\(e_S\mapsto(-1)^{\binom{n_0(S)}2}e_S\), where
\(n_0(S)\) is the number of beads in row zero. Apply the
same isometry to \(\Omega\). If the move leaves row zero,
the exponent changes by \(n_0(S)-1\) modulo two, and
if it enters row zero the change is \(n_0(S)\). Thus the
new sign is \((-1)^{1-\delta}\) times \((-1)\) to the
number of occupied sites strictly between the two ends
in the chosen order. For instance, on leaving row zero
that number is
\(n_0(S)-1-\# A_{<x}+\# B_{<y}\).
The common factor per step disappears in a squared norm.
We can therefore use the usual exterior replacement
of one factor in a wedge of occupied sites, with its
reordering sign. This convention applies to all auxiliary
moves below, including moves within a row. Write
\(\Omega_\sigma\) for the resulting unit vacuum vector,
unchanged for the plus sign.

Write \(T_{d,\epsilon}[a]\) for the moves of
\eqref{border:two} with these signs and additional coefficient
\(u^{ax}\) for a departure at \(x\), and put
\(U_d(u)=T_{d,1}[1]\). The half weight of a step from
rank \(M\) is \(M+x+d-k\) by \eqref{coh:degree}.
The omitted factors \(u^{M+d-k}\) are common to all
paths with the given list, of modulus one. Consequently
\[
 \kappa_\delta\Phi_A^\sigma(u)
   =\|U_{c_1}(u)\cdots U_{c_s}(u)\Omega_\sigma\|^2 .
\]
The Hermitian adjoint is \(D_d(u)=u^d T_{-d,1}[-1]\).
Disjoint replacements commute also in the exterior
convention, since the two removals and two insertions give
an even number of interchanges. A move followed by its
reverse has coefficient one. Hence \eqref{border:diff}
and \eqref{border:normal} still hold. The increment
vanishes for \(m<b\), and for \(0\le n<a_1\) only the
term with one lowering survives.

Under the hypotheses of \eqref{border:two} the two
realizations of a net move now give
\[
 T_{-B,\epsilon}[a]U_c(u)
       =(u^{ac}+\sigma u^{-B})T_{c-B,\epsilon+1}[a+1].
\]
In the first realization the sources are \(x,x+c\).
The same bead moves twice, so the exterior sign is that
of the net move. In the second the sources are
\(x-B,x\). The bead at \(x-B\) goes to the final site
and the bead at \(x\) replaces it. Relative to the net
move these two factors have been interchanged, giving
exactly the factor \(\sigma\). At \(c=c_\nu\) we have
\(a=\nu-2\) and \(B=b-\sum_{\mu<\nu}c_\mu\), so
\[
       |u^{ac}+\sigma u^{-B}|^2=B_{e_\nu}^\sigma(u).
\]
For \(n>0\), the vector \(T_{n,s+1}[l]\Omega_\sigma\)
has squared norm \(2n\) by the adjoint commutator on
the \(2n\) runners, since the adjoint kills the vacuum.
For \(n=0\) and even \(s\), the vector is
\(T_{0,1}[l]\Omega_\sigma\). It vanishes for \(\delta=0\).
For \(\delta=1\) only the site at \(k\) can move, and
it interchanges the two vacuum orders up to phases, giving
squared norm one. For \(n=0\) and odd \(s\), the last
move must be undone. Indeed both moves exchange rows,
so the signed difference in row lengths changes by
zero or by four in absolute value. It cannot change
from one to minus one, or conversely. The final rank
is zero, hence the vacuum order is unchanged, forcing
the second move to reverse the first. The two exterior
signs cancel.

Put \(c=c_s\). Its upward sources in a fixed vacuum order
are the integer intervals
\([k-c,k+\delta-1]\) and \([k+\delta-c,k-1]\) in the
two rows, with empty intervals allowed. An upward move
from \(x\) followed by its reverse has coefficient
\(u^{lx+(l-1)c}\). The sum over both intervals, identical
for the exchanged vacuum, is
\[
 u^{l(k-c)+(l-1)c}(1+u^{\delta l})
                     \sum_{a=0}^{c-1}u^{al}.
\]
The squared modulus is exactly the last factor in
\eqref{shellII:answer}. This proves both identities on the
unit circle and hence as Laurent polynomials.
\end{proof}

\begin{corollary}\label{shellII:sat}
Suppose \(A\) is separated and the increment of
Theorem~\ref{border:main} is positive, with
\(0\le n<a_1\). Write \(H\) for the total cohomology of
the enlarged list. If \(n>0\) or \(s\) is even, put
\(J=\{1,\ldots,s\}\). Otherwise put
\(J=\{1,\ldots,s-1\}\).
Then
\begin{equation}\label{shellII:unit}
         \max_{|u|=1}\Phi_{(A,b^r)}^-(u)
                 =\dim\operatorname{End}_\Gamma(H)
\end{equation}
if and only if the \(e_\nu\), \(\nu\in J\), have a common
\(2\)-adic valuation \(w\), with one additional requirement
when \(n=0\), \(s\) is odd and either \(\delta=1\) or
\(c_s>1\). In that case one also needs \(2^{w+1}\mid l\).

When \eqref{shellII:unit} holds, let \(g\) be the gcd
of \(e_\nu\) for \(\nu\in J\), also including \(l/2\)
in the gcd exactly when the additional requirement applies.
For a positive integer \(d\) the quantity
\[
                         j/2-d i\pmod{2d}
\]
is constant on the bidegrees of each label if and only
if \(d\mid g\) and \(g/d\) is odd.
\end{corollary}
\begin{proof}
In the separated inner list each label has just one
bidegree by Corollary~\ref{rnr:separated}, so
\(\Phi_A^-(u)=\Phi_A^+(1)\).
On the circle \(0\le B_e^\sigma\le4\) and
\(0\le C_{c,l}\le c^2\). The positive increment in
\eqref{shellII:answer} at \(u=1,\sigma=+1\) attains all
these upper bounds. To reach it for \(\sigma=-1\) we
therefore need \(u^{e_\nu}=-1\) for all \(\nu\in J\).
In the last case of the formula the remaining factors
require \(u^l=1\) precisely when \(\delta=1\) or \(c_s>1\).
For a simultaneous solution, the order of \(u\) divides
\(2e_\nu\) and does not divide \(e_\nu\), so its \(2\)-part
must equal \(2^{w+1}\) for every \(\nu\in J\). Conversely
\(u=\exp(\pi\mathrm i/2^w)\) works under the stated conditions.

For any \(d\ge1\) consider \(u=\exp(\pi\mathrm i/d)\).
By definition,
\[
 \Phi_{(A,b^r)}^-(u)
   =\sum_\rho\left|\sum_{i,x}(-1)^i M_{\rho,i,x}u^x\right|^2
   \le\sum_\rho\left(\sum_{i,x}M_{\rho,i,x}\right)^2 .
\]
Equality is equivalent to the phases \((-1)^iu^x\) agreeing
within each label, precisely the asserted congruence.
The product test above requires \(e_\nu/d\) to be odd
integers for \(\nu\in J\), and \(d\mid l/2\) whenever
the additional requirement applies. Since \(l/2\) in
that case is divisible by \(2^w\), we have \(v_2(g)=w\).
The conditions are therefore \(d\mid g\) and \(g/d\)
odd, as claimed.
\end{proof}

\begin{example}[Three distinct lengths or two equal shorter ones]
Take a triple from Corollary~\ref{border:triple} with positive
overlap and put \(g=a-b\). Here \(e_1=e_2=g\). Apart from
the constant inner term, the polynomials are
\[
   \lambda\left(6+4\sigma(u^g+u^{-g})+u^{2g}+u^{-2g}\right),
   \qquad
   \lambda=\begin{cases}
             1 & a=b+c\text{ in }B,C,\\
             2(b+c-a)/\kappa_\delta & a<b+c.
            \end{cases}
\]
Thus two copies of one label in opposite parities have
absolute weight difference exactly \(2(a-b)\). Two copies
in the same parity can differ in weight only by \(0\) or
\(4(a-b)\).
\end{example}

\begin{example}
For the lengths of Example~\ref{border:late} the exponents
are \(t(\nu2^{r-\nu}-3)\). Each is an odd multiple of
\(t\), so the congruence holds with \(t\) in place of
\(g\), by using \(u=\exp(\pi\mathrm i/t)\).
For \((3,1,1,1)\) in \(B,C\) the situation is different.
Here \(e_1=e_2=l=2\), and the additional divisibility
condition fails. With \(X=u^2+u^{-2}\) the two polynomials
are \(288+(2+\sigma X)^2(2+X)\). Their half difference is
\[
               8+8(u^2+u^{-2})+4(u^4+u^{-4}).
\]
In particular eight ordered pairs of copies in opposite
parities have the very same weight.
\end{example}

\begin{corollary}\label{shellII:fixed}
Let \(E_{2x},O_{2x}\) denote the even and odd parts of
weight \(2x\), and set
\[
   W(A)=\sum_x\langle E_{2x},O_{2x}\rangle_\Gamma,\qquad
   \Delta W=W(A,b^r)-p W(A).
\]
For \(0<n<a_1\) one has
\begin{equation}\label{shellII:relations}
 \Delta W=\frac{nh}{\kappa_\delta}
 \sum_{\substack{\epsilon\in\{-1,0,1\}^s,\ 
                   \sum_\nu\epsilon_\nu e_\nu=0\\
                   |\operatorname{supp}\epsilon|\ {\rm odd}}}
                             2^{s-|\operatorname{supp}\epsilon|}.
\end{equation}
In particular the increment is zero for \(s\le3\).
For \(s=4\) it is \(8nh/\kappa_\delta\) if
\(c_2=c_3+3c_4-n\), and zero otherwise.
For \(n=0\) and \(s=3\) the increment is \(4h\) if
\(\delta=1\) and \(c_2=c_3\), and zero otherwise.
\end{corollary}
\begin{proof}
In each list \(4W=[u^0](\Phi^+-\Phi^-)\). For strict
excess expand \eqref{shellII:answer}. Choosing a constant
gives a factor of two, and subtraction keeps only the odd
numbers of nonconstant choices, with another factor of two.
This proves \eqref{shellII:relations}. The \(e_\nu\)
are positive, \(e_1=e_2\), and
\(e_{\nu+1}-e_\nu=(\nu-1)(c_{\nu+1}-c_\nu)\le0\).
With at most three factors an odd relation is impossible.
With four factors the only possibility is that one of
\(e_1,e_2\) equals \(e_3+e_4\). Substitution gives the
condition claimed. There are two choices of the large
term, two orientations and one unused constant factor.

For \(n=0,\ s=3\) put \(L=c_2+c_3\). The first two
factors have difference
\(8(u^L+u^{-L})\) between the positive and negative products.
The common remaining factor \(B_{2\delta}^+ C_{c_3,2}\)
has largest exponent \(2(c_3-1+\delta)\le L\), with
equality exactly for \(\delta=1,\ c_2=c_3\). Then its
top and bottom coefficients are both one. Taking the
constant term proves the last statement.
\end{proof}

For example the shorter lengths \(7,7,2,2\) are separated.
Appending \(17\) gives \(n=1\) and \(e=(10,10,5,5)\).
Thus \(W=8\) for \(B,C\) and \(W=4\) for the twisted
even orthogonal group. At equality the choice \(1,1,1\)
followed by \(3\) gives \(W=4\) in \(B,C\), in agreement
with the eight ordered pairs above.

\begin{example}[Overlap at a fixed weight]\label{prop:c6}
For \(B_6,C_6\) take the four cycles \(1,1,1,3\).
Use strings for rows of a symbol, with a dash for the
empty row, and reduce each symbol by removing common initial
zeros and decreasing the remaining entries whenever possible.
For three final labels the complete polynomials are
\[
\begin{aligned}
 P_{(013,1235)}&=z^{20}t^{10}+2z^{23}t^{18},\\
 P_{(123,13)}&=z^{20}t^{14}+2z^{21}t^{14},\\
 P_{(13,3)}&=z^{24}t^{22}+2z^{25}t^{22}.
\end{aligned}
\]
Here are the intermediate labels and bidegrees, with the
factor from the first three cycles separated from the last.
\[
\begin{array}{c|c|c|c|c}
 \toprule
 \text{Target}& S& f_S & (i,j)_{\text{inner}}&(i,j)_{\text{last}}\\
 \midrule
 (013,1235)&(0123,123)&1&(9,0)&(11,10)\\
           &(-,013)&2&(13,12)&(10,6)\\
 \midrule
 (123,13)&(013,12)&1&(10,6)&(10,8)\\
         &(0123,1)&2&(10,6)&(11,8)\\
 \midrule
 (13,3)&(03,1)&1&(13,12)&(11,10)\\
       &(-,013)&2&(13,12)&(12,10)\\
 \bottomrule
\end{array}
\]
Indeed, for the first target the possible last removals
are \(5\mapsto2\) and \(3\mapsto0\), in the second and first
rows respectively. For each of the other two targets they are the two
removals \(3\mapsto0\), one from each row. To see the inner
counts, list the sets of rank-two predecessors under unit
removal for the six rows of the table, obtaining
\[
\begin{array}{ll}
 \{(012,12)\}, &\{(01,2),(-,2)\},\\
 \{(01,2)\}, &\{(012,12),(0,12)\},\\
 \{(0,12)\}, &\{(01,2),(-,2)\}.
\end{array}
\]
Each displayed predecessor has one unit-step path from rank
zero. Applying \eqref{coh:degree} gives the two columns of
bidegrees. For the second target the alternating polynomial
is just \(-t^{14}\). Even keeping every weight separately
therefore loses a pair of occurrences. The last two
targets contribute \(1\cdot2+1\cdot2=4\) to \(W\).
By Corollary~\ref{shellII:fixed} they account for the
entire overlap at equal weights. The first target has
its two parities at different weights.
\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.28cm,>=stealth,font=\small]
\draw[->] (-.5,-1.5) -- (5.85,-1.5) node[right] {\(i\)};
\draw[->] (-.5,-1.5) -- (-.5,14.9) node[above] {\(j\)};
\foreach \x/\lab in {0/20,1/21,2/22,3/23,4/24,5/25}{
 \draw (\x,-1.5)--(\x,-1.9) node[below]{\(\lab\)};}
\foreach \y/\lab in {0/10,4/14,8/18,12/22}{
 \draw[black!22] (-.5,\y)--(5.4,\y);
 \node[left] at (-.5,\y){\(\lab\)};}
\draw[ink,semithick,dashed] (0,0)--(3,8);
\draw[ink,semithick] (0,4)--(1,4) (4,12)--(5,12);
\foreach \x/\y in {0/0,0/4,4/12}{
 \fill[ink] (\x,\y) circle[radius=2.6pt];}
\foreach \x/\y in {3/8,1/4,5/12}{
 \draw[fill=white,semithick] (\x,\y) circle[radius=2.8pt];
 \node[right] at (\x+.02,\y){\(\scriptstyle 2\)};}
\node[align=left,anchor=west,font=\footnotesize] at (6.25,6)
  {\(\bullet\) Even, one copy\\[3pt]\(\circ\) Odd, two copies\\[6pt]
   Lines join copies\\of the same label.};
\end{tikzpicture}
\end{center}
\end{example}

\begin{example}[An unbounded overlap at equal weights]
Let \(d>6\), \(k\ge1\) and take the list
\((d^k,3,1,1,1)\) in split \(B,C\).
The inner sum is six, so Theorem~\ref{shellII:both}
multiplies each of \(\Phi^+\) and \(\Phi^-\) by
\(p=(2d)^k k!\). Examples~\ref{border:singletons} and~\ref{prop:c6},
together with \eqref{prop:overlap}, therefore give
\[
       W=4(2d)^k k!,\qquad
       \langle E,O\rangle_\Gamma=16(2d)^k k!.
\]
Here \(E,O\) denote the even and odd parts. By
\cite[Theorem~7.6]{ZPart} this list is positive
precisely for \(k=1,3\). With either choice the overlap
at equal weights is unbounded as \(d\) varies, accounting
for one quarter of the entire overlap.
\end{example}

\section{Cyclic blocks in type \texorpdfstring{\(A\)}{A}}\label{cab:section}

\subsection{A relative rotation and its calibration}
Use \(\epsilon=0,1\) for the split and unitary forms, respectively,
and write \(F_\epsilon\) for their ordinary Frobenius. In a braid
product \(\theta\) acts by reversal of the simple indices if
\(\epsilon=1\), and trivially otherwise. In \(S_n\) let \(\omega\)
be reversal of the coordinates. A coordinate block of size \(k\)
will mean an interval, with all the simple reflections internal
to it.

In this section only, the parameters \((d,k,r)\) replace
the earlier \((b,r,m)\), so \(r\) now counts stationary
points. At unitary size two we use the identity choice here.
The additional square is included in Section~\ref{transfer:section}.

Suppose \(n=dk+r\) with \(d\ge2,\ k\ge1,\ r=0\) or \(1\).
Use \(d\) moving blocks of size \(k\) and, for \(r=1\), one
stationary point. Write \(I\) for the parabolic given by the
moving blocks. On \(d+r\) points specify the relative rotation by the
parameters in the table
\begin{equation}\label{cab:table}
\begin{array}{c|ccc}
 & D&\kappa&a=2d\kappa/D\\ \hline
 \epsilon=0 & d &1&2\\
 \epsilon=1,\ d\text{ odd}&2d&1&1\\
 \epsilon=1,\ d\equiv0\pmod4&d&1&2\\
 \epsilon=1,\ d\equiv2\pmod4,\ d>2&d&2&4\\
 \epsilon=1,\ d=2&2&0&0
\end{array}
\end{equation}
Put \(\alpha=2\pi\kappa/D\), using the real number \(\pi\)
in angles. The angle \(\alpha+\epsilon\pi\) is a generator of
the rotations of a regular \(d\)-gon. For the fourth line this
uses \(\gcd(d,d/2+2)=1\). Put the stationary point at the
centre when present. Use a generic projection onto a line to
order the points. Rotate the configuration through the angle
\(\alpha\) in the positive direction. After rotation the
projected coordinates form the original set, negated for
\(\epsilon=1\). This defines a braid of the ordered strands, with
the endpoint configuration identified by order. Replace each
moving strand by \(k\) parallel strands with no internal turns.
Call the resulting outer braid \(\mathbf c\), with initial and
final block orders taken so that \(\mathbf c\) carries
\(\theta(I)\) increasingly within blocks to \(I\).
It is a product of positive exchanges of consecutive blocks.
In particular it is a positive relative gallery.

Here are details of the braid assertions. The real order chamber
of projected coordinates, including arbitrary imaginary parts,
is contractible. End identifications through it introduce no
braid. Every pair crosses at most once since \(0\le\alpha\le\pi\),
always positively, and coincident crossing times may be separated
by a small perturbation. This gives a reduced lift. Cabled
crossings preserve the internal orders. On the braid group
a half turn acts by the diagram involution, since each adjacent
exchange is carried to the reversed exchange. Consequently the
\(D\) successive diagram translates follow the original rotation
through a total of \(\kappa\) turns. On each cable, keeping the
strands parallel removes the \(\kappa\) internal turns from
rigid rotation. In formulas, writing \(\pi_I\) for the product
of the internal full twists,
\begin{equation}\label{cab:rel}
        (\mathbf c\theta)^D=(\pi_G\pi_I^{-1})^\kappa .
\end{equation}
For the last observation one can use disjoint small discs
at the moving centres. Translation of the discs and rotation
within them can be performed successively or simultaneously by
a homotopy. Rigid rotation is the full twist, as a half turn
of a generic configuration crosses every pair once. This proves
\eqref{cab:rel}. The effective permutation \(\beta(\mathbf c)
\omega^\epsilon\) acts on the blocks by a \(d\)-cycle.

The same results below hold for any positive relative gallery
with these block data (including the effective cycle and its
optional fixed point), carrying simple roots inside each block
to the required positive simple roots at each relative step,
whose braid satisfies \eqref{cab:rel}. For example without a
stationary point in the split case, shifting the first block
past all the others by positive exchanges has this property.
On the \(d\) centres this is the braid \(s_1\cdots s_{d-1}\)
up to reversal. Its \(d\)-th power is the full twist, as can
also be seen by moving the points onto a circle in their cyclic
order and rotating by one spacing. Cabling removes the internal
full twists as above.

Put \(\Delta_k^a\) on just one moving block and write
\[
               \mathbf b_0=\Delta_k^a\mathbf c .
\]
Transport across the cable acts on internal generators by
relabeling, with the graph involution in the twisted case.
The internal half twist is unchanged by diagram reversal.
Every moving block receives \(D/d\) copies. Since
\(aD/d=2\kappa\), it follows that
\begin{equation}\label{cab:anchor}
           (\mathbf b_0\theta)^D=\pi_G^\kappa .
\end{equation}

\begin{lemma}\label{cab:regular}
For the braid \(\mathbf b_0\) in \eqref{cab:anchor} the cohomology
has a single degree and weight for each occurring label \(\lambda\).
Apply Theorem~\ref{rnr:block} with inner size \(r\), cycle length
\(d\), number of cycles \(k\), and source \(\mu=(r)\) (empty
for \(r=0\)). The nonzero rows are exactly the occurring labels,
and their degrees and weights are
\begin{equation}\label{cab:ij}
             I_\lambda=I_{\lambda\mu},\qquad
             J_\lambda=J_{\lambda\mu}=2\kappa C_\lambda/D .
\end{equation}
\end{lemma}
\begin{proof}
For each \(j\) from \(1\) to \(k\) put \(n_j=r+jd\), with
\(n_0=r\). Starting with the empty word \(\mathbf p_0\), insert
\(\mathbf p_{j-1}\) on the inner block of the elementary word
\(\mathbf c_j\) of size \(d\) and total size \(n_j\), obtaining
\(\mathbf p_j=\mathbf p_{j-1}\mathbf c_j\). Use
\eqref{rnr:split} on the split side and \eqref{gum:words}
on the unitary side. Let \(\theta_j\) denote the diagram action
at size \(n_j\), and \(\pi_j\) the corresponding full twist,
embedded on that group of strands.

The operator \(\mathbf c_j\theta_j\) conjugates an inner
positive generator to its image under \(\theta_{j-1}\).
This follows from length additivity with an inner simple
reflection on either side and the action on the inner interval.
Further,
\[
       (\mathbf c_j\theta_j)^D
               =(\pi_j\pi_{j-1}^{-1})^\kappa .
\]
For the unitary case this is \eqref{rwt:power}, and for the
split case it is the periodicity of the elementary braid
\cite[\S1, p.~3 of the preprint]{DudasGL}. Thus
\[
 (\mathbf p_j\theta_j)^D
     =(\mathbf p_{j-1}\theta_{j-1})^D
           (\pi_j\pi_{j-1}^{-1})^\kappa=\pi_j^\kappa
\]
by induction, since the full twist on at most one strand
is trivial. In the first equality the power of the inner
diagram operator disappears since its order divides \(D\).

Now \(\mathbf b_0\Delta^\epsilon\) and
\(\mathbf p_k\Delta^\epsilon\) have the same ordinary \(D\)-th
power, equal to \(\pi_G^\kappa\) in the split case and
\(\pi_G^{\kappa+D/2}\) in the unitary case. By uniqueness of
braid roots up to conjugacy \cite{Gonzalez} they are conjugate.
As \(\Delta\) induces diagram reversal, the original two
positive braids are twisted conjugate. Theorem~7.1 of \cite{ZConcentration}
transports the actual cohomology. On the iterated word the
initial group has just its trivial unipotent label, so
Theorem~\ref{rnr:block} and transitivity give the first two
equalities in \eqref{cab:ij}. Finally, on each split or
unitary hook move \(x\mapsto y=x+d\) out of size \(m\)
the change of \(C\) is \(d(m+y-l)\) for a beta-set of
size \(l\), by the consecutive contents of the hook.
Its weight is \(2\kappa/D\) times this difference. These
weights telescope from \(C_\mu=0\), giving the last equality.
\end{proof}

\subsection{Folding and the multiplicity}
Let \(\mathbf U\) be the local word obtained by placing arbitrary
positive internal words on the blocks and following them once
around the cycle. They can all be moved to a chosen block by
the length-additive block exchange relations and cyclic shift.
When a word crosses a unitary endpoint reverse its simple
\emph{indices}, keeping the order of its letters. After a
circuit the local finite group is
\[
 H=\begin{cases}
       \mathrm{GU}_k(q^d)&\epsilon d\text{ odd},\\
       \mathrm{GL}_k(q^d)&\epsilon d\text{ even}.
    \end{cases}
\]
Indeed on the product of \(d\) copies of \(\mathrm{GL}_k\)
the relative Frobenius permutes the factors cyclically, applying
the field map and the indicated graph involution in each
step. Its \(d\)-th power on one factor is the asserted
Frobenius, up to a change of basis by Lang's theorem.
Once all words but one are empty, the endpoint equations
determine the other \(d-1\) flags by successive Frobenius
images. Projection to the remaining flag gives the folded
gallery, with inverse given by these images, up to universal
homeomorphisms if the initial factor is changed. This is also
a direct proof of folding on multiplicity spaces.

Use a common field power divisible by \(2d\) and by the orders
needed for the lifts. A local weight \(j\) stays \(j\) on this
scale: if the common power is \(F^u\), the local Frobenius over
\(q^d\) is raised to \(u/d\), with absolute value
\((q^d)^{ju/(2d)}=q^{ju/2}\).
Denote the resulting ambient gallery by \(X(\operatorname{cab}(\mathbf U))\).
In particular, \(\mathbf U=\Delta_k^a\) gives the preceding calibration.

We recall the partition notation. The Schur functions are
\(s_\lambda\), and \(c^\chi_{\mu_0,\ldots,\mu_{d-1}}\) is the
coefficient of \(s_\chi\) in \(\prod_i s_{\mu_i}\). Equivalently
it is a restriction multiplicity from the symmetric group to
the corresponding product subgroup, by the Frobenius characteristic
map. For the \(d\)-quotient of \(\lambda\) take the distinct beads
\(\lambda_i+M-i,\ 1\le i\le M\), with \(M\) a sufficiently large
multiple of \(d\). In residue \(u\) replace each site by
\((x-u)/d\) and read the resulting bead set as a partition
\(\lambda^{(u)}\) with its own bead count. Sliding all beads
down on their runners to the lowest available sites gives the
\(d\)-core of \(\lambda\). Increasing \(M\) by \(d\) adds one
initial bead to each runner, leaving the partitions unchanged.
Put
\begin{equation}\label{cab:lr}
  c_{\lambda\chi}=
   \begin{cases}
   c^\chi_{\lambda^{(0)},\ldots,\lambda^{(d-1)}}&
     \text{if the core is empty for \(r=0\), or \((1)\) for \(r=1\)},\\
   0&\text{otherwise}.
   \end{cases}
\end{equation}

\begin{lemma}\label{cab:virtual}
The absolute Euler multiplicity of the relative functor
for \(\mathbf c\) from \(\chi\vdash k\) to \(\lambda\vdash n\)
is \(c_{\lambda\chi}\).
\end{lemma}
\begin{proof}
Recall the type \(A\) character rule. Up to a sign on each
unitary label, the Euler vector of an ordinary flag word of
product \(w\) is the column of symmetric-group character
values at \(w\omega^\epsilon\)
\cite{DL,LSunitary}. It holds for positive words as well,
by specializing the weighted trace formula at \(1\)
\cite[Corollary~3.3.8(i)]{DMR}.
We explain explicitly the resulting transformation.
Inserting a local word with effective permutation of type
\(\nu\) changes the effective global type to
\((d\nu_1,d\nu_2,\ldots,1^r)\) since returning to a block takes
\(d\) steps, and on return the permutation is exactly the
effective local permutation, including its graph reversal.
All \(\nu\) are available. The ordinary character table is
invertible. By actual transitivity followed by Euler
specialization, the relative map in symmetric-function
coordinates, up to source and target label signs, therefore
takes
\[
                p_\nu\longmapsto p_{d\nu}\,p_1^r .
\]
Here \(p_i\) is the power sum and \(p_\nu=\prod p_{\nu_i}\).
Equivalently this is the Adams operation \(\psi_d\) on power
sums, followed by the singleton factor.

To compute the coefficient, use the ordinary
Murnaghan--Nakayama rule on the cycles of lengths \(d\nu_i\),
leaving \(r\) boxes to the end. Each removal moves one bead
down a single runner by \(\nu_i\) places. Thus one must have
the prescribed core. The sign from beads passed on the same
runner is exactly the ribbon sign for that quotient partition.
To see that the sign from all other beads is independent of
the history, order the beads first by residue and then by site and compare
with their total order by site. At a move, the change in the
sign of this sorting permutation counts precisely the crossed
beads of different residue. These signs telescope to a sign
depending only on the initial and terminal sets. Assigning
each cycle to its runner and applying the character rule there
gives the induced character from the tensor product of the
quotient labels. Indeed cosets fixed by a permutation are
the assignments of its cycles to ordered sets of the prescribed
sizes. The multiplicity of \(\chi\) in that induced character
is \eqref{cab:lr} by the Frobenius characteristic rule
\cite{JamesKerber,Macdonald}. Comparing character columns gives
the assertion, including the zero case.
\end{proof}

\begin{theorem}\label{cab:actual}
Put \(d_\chi=2N_k-A_\chi\), \(C_\chi=2N_k-a_\chi-A_\chi\)
for \(N_k=\binom{k}{2}\). For every choice of the local
positive words the spectrum is
\begin{equation}\label{cab:answer}
 P_\lambda(X(\operatorname{cab}(\mathbf U));z,t)
    =\sum_{\chi\vdash k} c_{\lambda\chi}\,
           z^{I_\lambda-a d_\chi}t^{J_\lambda-a C_\chi}
                 P_\chi(X_H(\mathbf U);z,t).
\end{equation}
If every coefficient in the row is zero the answer is zero
and \(I_\lambda,J_\lambda\) need not be assigned. Formula
\eqref{cab:ij} and Theorem~\ref{rnr:block} specify all exponents.
In particular the relative multiplicity space itself has a
single degree and a single weight whenever it is nonzero.
\end{theorem}
\begin{proof}
For the local word \(\Delta_k^a\) every \(\chi\) occurs with
multiplicity \(\dim S^\chi\), in degree \(a d_\chi\) and weight
\(a C_\chi\). For even \(a\) this is the split rational flag
set followed by \(a/2\) full twists. For \(a=1\) it is
Lemma~8.2 of \cite{ZConcentration}. The contracted product of
\cite[Proposition 7.19]{PDM} is an actual direct sum over
these local labels. By Lemma~\ref{cab:regular} its target
has just one bidegree per label. Thus each nonzero relative
summand must be in the difference bidegree in \eqref{cab:answer},
and its absolute Euler multiplicity is its dimension.
Lemma~\ref{cab:virtual} determines this number. Applying
transitivity again with the arbitrary local input proves
the theorem. After a common defining power the eigenvalue on
each relative summand is the quotient of those on the two
calibrating spaces, by Theorem~5.1 of \cite{ZConcentration} and the actual
tensor product. This also excludes nontrivial Jordan blocks.
\end{proof}

\begin{example}
For \(k=2,d=2,r=0\) the five partitions of \(4\) have
quotients with either one diagram of size two, or a box on
each runner. For \(\lambda=(2,2)\) the quotient is
\(((1),(1))\), so both source labels contribute once.
In the split case \(\mathbf b_0\) is conjugate to the longest
lift. The weight and degree of \(\lambda\) there are \(6,8\),
respectively, by the complement formula and disjointness.
The shifts for \((2)\) and \((1,1)\) are respectively
\((4,2)\) and \((6,6)\) in degree, weight order. For one
local open simple the two local bidegrees are \((2,2)\)
and \((1,0)\). The resulting bidegrees \((6,4),(7,6)\)
exhibit an actual parity overlap. In the unitary case of
the same two blocks \(a=0\), and ordinary rational parabolic
induction gives both shifts zero.
\end{example}

For clarity about the trivial period, \(d=1\) with no extra
point gives the local word itself. With one stationary point
take \(\mathbf c=\pi_G\pi_I^{-1}\) in split type and
\(\mathbf c=\Delta_I^{-1}\Delta_G\) in unitary type. These
are positive relative words since the first moves the extra strand
all the way across the block and back, and the second moves it
across once. For the split choice insert a local full twist,
and for the unitary choice a local half twist. The same proof
applies with \(a=2,1\), respectively, and ambient calibration
\((I_\lambda,J_\lambda)=(a d_\lambda,a C_\lambda)\).
Replace \eqref{cab:lr} by the one-box branching coefficient,
since the operation is multiplication by \(p_1\).

\subsection{Exactly when local labels can meet}

For \(\chi,\psi\vdash k\) let \(g_{\chi\psi\nu}\) denote a
Kronecker coefficient, the multiplicity of \(S^\nu\) in
\(S^\chi\otimes S^\psi\). Write \(s_\nu(1^d)\) for evaluation
at \(d\) ones. In this subsection take \(d\ge2\).

\begin{theorem}\label{cab:fusion}
The number of common target copies counted with the product
of the two relative multiplicities is
\begin{equation}\label{cab:k}
 K_d(\chi,\psi)
  =\sum_{\boldsymbol\mu}c^\chi_{\boldsymbol\mu}
                          c^\psi_{\boldsymbol\mu}
  =\sum_{\nu\vdash k} g_{\chi\psi\nu}\,s_\nu(1^d).
\end{equation}
In particular common targets exist exactly for \(K_d>0\).
If \(\chi=(k-u,1^u),\ \psi=(k-v,1^v)\), this is equivalent
to \(d\ge |u-v|+1\). For arbitrary \(\chi,\psi\) it suffices
that \(d\ge k-|\chi\cap\psi|+1\), and \(d\ge k\) is the sharp
threshold for all pairs.

Parity disjointness holds after cabling exactly when, for
every \(\chi,\psi\) with \(K_d(\chi,\psi)>0\) and every pair
of actual local occurrences in degrees \(i,i'\), one has
\[
                     i-a d_\chi\equiv i'-a d_\psi\pmod2 .
\]
For disjointness by degree replace congruence by equality.
The same test includes \(\chi=\psi\).
\end{theorem}
\begin{proof}
A fixed core and an arbitrary ordered \(d\)-tuple of partitions
of total size \(k\) reconstruct exactly one partition, by
reversing the bead construction with sufficiently many beads.
Thus \eqref{cab:answer} gives the first sum and the two
disjointness tests. Frobenius reciprocity writes the first sum
as the sum over weak compositions \(k=\sum k_i\) of
the inner products of the restrictions to \(\prod S_{k_i}\).
The direct sum of the permutation modules on their cosets
is \((K^d)^{\otimes k}\), with the symmetric group permuting
tensor factors, as seen by grouping words on \(d\) letters by content.
Taking the inner product with \(S^\chi\otimes S^\psi\) and
using Schur--Weyl duality proves the second sum.

If \(m\) factors are nonempty, the reflection representation
of \(S_k\) restricts to the sum of the \(m\) reflection
representations and \(m-1\) trivial lines. The hook with leg
\(u\) is its \(u\)-th exterior power. Thus a common summand
on restriction must consist of hooks with total leg \(l\)
satisfying \(l\le u,v\le l+m-1\). This gives the lower bound.
For the other direction, \(\chi\cap\psi\) is a common
subpartition, and each target can be built from it by
\(k-|\chi\cap\psi|\) successive one-box additions. Branching
therefore gives a common tuple consisting of this diagram
and those singletons, padded by empty diagrams. For hooks
the number of singletons required is \(|u-v|\), proving
sharpness, in particular for a row and a column.
\end{proof}

\begin{corollary}\label{cab:levi}
Suppose an ordinary rational Levi contains several independent
blocks with specified actual spectra. Fold each orbit of
isomorphic factors first and take a common defining power.
For a split general linear Levi the actual output is obtained
by multiplying the polynomials and applying the usual
Littlewood--Richardson induction coefficients. Thus the parity
test uses all tuples with a common output label. If several
orbits of the same period are folded into one larger cyclic
block whose local group is split, with the smaller factors
forming a split rational Levi in that group, apply the same
multiplication \emph{inside} that block and then
\eqref{cab:answer}. An odd period in the unitary case instead
requires the actual local unitary spectrum.
\end{corollary}
\begin{proof}
In the rational Levi situation a flag gallery keeps the
corresponding rational partial flag. Its fibre is the
product of the Levi galleries. Permuting the rational partial
flags gives ordinary Harish--Chandra induction in each degree,
which is exact. For general linear groups its branching
coefficients are the stated ones, by the principal-series
Hecke equivalence and semisimple deformation. For one orbit
of larger blocks the local folded word is itself a product
on a rational Levi, so the first assertion applies before
the cyclic transfer. This also explains why inputs of distinct
periods require their actual Levi factorization before applying
a product rule.
\end{proof}

For the analogous elementary fusion test in a fixed ordinary
Harish--Chandra series of type \(B\), write the two local
bipartitions as \((\gamma_0,\gamma_1)\) and
\((\eta_0,\eta_1)\). Suppose the remaining inducing factors
are individual split one-dimensional general linear groups,
and the final bipartition size is \(m\), using enough such
factors for each local label. A common output exists exactly
when
\[
             m\ge |\gamma_0\cup\eta_0|+|\gamma_1\cup\eta_1| .
\]
Indeed the type \(B\) relative Hecke algebra branching graph
adds one box in either diagram at every step. This follows
by semisimple deformation to the signed permutation group,
where restriction is deletion of the last box of a standard
bitableau. The same conclusion holds for the usual unequal
positive parameters since the positive-parameter trace form
is definite as in Section~\ref{c:hecke}. The common
bipartition must contain the two diagram unions, which are
themselves partition diagrams and can be enlarged one box
at a time. Distinct cuspidal series stay distinct by
Harish--Chandra uniqueness of cuspidal support \cite{DVV}.
This test concerns actual local degrees, so two individually
disjoint inputs can still create an overlap.

\section{Removing the internal half twists}\label{transfer:section}

\subsection{Interleaving the cycles and removing the internal turns}

For the angular signed block keep \eqref{ord:sines} and
\eqref{ord:choice}.  The \(r\) coordinates with the same
index \(j\) form one interval, called a moving block.  Indeed
as the phase varies in its prescribed range distinct indices
have disjoint ranges of sine values.  In type \(A\) use the
following analogous construction.  The inner \(m\) coordinates
are at zero.  For each of \(r\) copies take a distinct parameter
\(0<\xi<1/4\) and use the values in the following table.
The index \(j\) runs from \(0\) to \(b-1\), cyclically.
Put \(s=b/2\) in the even rows and let \(k_0=1\) for
\(4\mid b\) and \(k_0=2\) for the square with \(b>2\).
\[
\begin{array}{c|c|c}
 &\text{value at }j&\text{action on }j\\ \hline
 \mathrm{GL},\ b\ge2
       &-\sin(2\pi(j+\xi)/b)& j+1\\
 \mathrm{GU},\ b\text{ odd}
       &(-1)^{j+1}\sin(\pi(j+\xi)/b)&j+1\\
 \mathrm{GU},\ b>2\text{ even}
       &-\sin(\pi(j+\xi)/s)& j+s+k_0
\end{array}
\]
Order the values increasingly, placing the \(m\) inner
coordinates consecutively.  The ranges for distinct \(j\)
are disjoint by the sine addition formulas.  Thus again each
index gives one moving block.  The last column specifies the
effective permutation, that is, the ordinary permutation
multiplied on the right by the global reversal \(\omega\)
in the unitary case.  On the inner interval the effective
permutation is the identity or the inner reversal, respectively.
The positive reduced lift of the resulting ordinary permutation
is denoted by \(\mathbf B\).  In signed types \(\mathbf B\)
means the reduced lift of \(c\) of Section~\ref{c:steps}.

There are two boundary conventions in type \(A\).  For
\(\mathrm{GL}\) with \(b=1\) put the single moving block to
the left of the inner interval.  For \(\mathrm{GU}\) with
\(b=2\) put one moving block on either side.  Take
\(\mathbf B=\pi_n\pi_m^{-1}\) for the split case and for
the extra unitary square, and \(\mathbf B=1\) for the
ordinary unitary choice.

Let \(I\) denote the simple roots internal to the inner group
and \(J\) their union with all the type \(A_{r-1}\) systems
within the moving blocks.  For the signed system these latter
roots are the consecutive differences, including when \(m=0\).
Use \(\theta\) for the diagram action on the ambient group.

\begin{lemma}\label{rnr:angular}
The relative word \(\mathbf B\) with parabolic \(I\) gives
Theorem~\ref{rnr:block}.  It admits a positive factorization
\begin{equation}\label{rnr:factor}
            \mathbf B=\left(\prod_{j=0}^{b-1}
                            \Delta_{r,j}^{a_j}\right)\mathbf C,
           \qquad \sum_j a_j=a,\qquad a_j\ge0 ,
\end{equation}
where \(\Delta_{r,j}\) is the internal half twist on moving
block \(j\).  Here \(\mathbf C\) is a positive relative
gallery for \(J\), with induced inner group unchanged.
Its relative Frobenius cycles the moving factors.  Folding
them gives
\begin{equation}\label{rnr:fold}
 H=\begin{cases}
        \mathrm{GU}_r(q^b)&\text{in signed types or for odd
                                  unitary }b,\\
        \mathrm{GL}_r(q^b)&\text{otherwise}.
    \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
For signed types use the interleaving result
\cite[Theorems~11.3 and~12.6]{ZConcentration}. In type \(A\)
first take the product of the elementary words in their
successive intervals, innermost first.  Each step carries the
prescribed inner positive system increasingly onto the one
at the start of the step, with the graph action included.
Hence the product is reduced in the cases of the table,
and its effective permutation has the displayed cycles,
listed separately on each side of the inner interval.
More explicitly, on a single cycle write \(L_i=i\) and
\(H_i=N+1-i\), where \(N\) is the rank in that step.
In \eqref{rnr:split} the order around the cycle is the
\(L_i\)'s in increasing subscript followed by the \(H_i\)'s
in increasing subscript.  The unitary cycles are those given
after \eqref{gum:words}.  The outer effective permutation
reverses the remaining interval in the unitary case, so
left multiplication by the next inner word simply installs
its own effective permutation there.

Sort each cycle separately on the two sides.
For a single cycle in the split case \eqref{rnr:split}
is increasing on each outer interval.  Its sorted version
has the same length \(2m+b-1\), by the crossing count
below with just one cycle.  Consequently if \(x\) sorts
the outer coordinates, both factorizations of
\(vx^{-1}=x^{-1}(xvx^{-1})\) are length additive.
For the unitary case use the sorting identities in
\cite[\S9.4, proof of (9.11)]{ZConcentration}. They give the twisted braid
conjugations also in the presence of the other cycles.
Indeed the outer relative word moves every braid internal
to its inner interval across it by the induced diagram
action.  This follows from the positive simple root
identities and length additivity.  A sorting on a cycle
outside this interval commutes with the inner braid on
the left of that word.

To interleave the sorted cycles vary positive amplitudes
of the displayed trigonometric functions, starting with
successive amplitudes far enough apart to have separate
intervals on each side and ending at equal amplitudes.
For the split row subtract the angle \(u\) inside the sine.
Advancing by \(2\pi/b\) has the indicated action and every
non-inner difference has exactly two zeros in a full turn.
There is no endpoint zero at a regular order.  Thus the
length at every regular order is
\[
                   \frac2b\left(\binom n2-\binom m2\right).
\]
For the odd unitary row use a half turn in \(b\) equal
steps as in Section~\ref{c:steps}, obtaining half this length.
For the even unitary row first use the split shift \(j+1\).
Its permutation commutes with reversal, fixes the inner
interval pointwise and its \(k_0\)-th power gives the
ordinary permutation required.  The latter power is
length additive since \(2\pi k_0/b<\pi\), so no difference
has two zeros in that interval.  These counts agree with
the sums of the elementary lengths.

For generic phases each change of order along a generic
amplitude path is an adjacent interchange, or two commuting
mirror interchanges for even \(b\).  Indeed the equalities
in logarithmic amplitudes are affine hyperplanes.  A repeated
hyperplane for the same two cycles would require equal ratios
of sine values on the two cycles, with independent phases.
Such a ratio on one cycle is nonconstant except for identical
or antipodal indices.  The latter give precisely the mirror
interchanges.  Choose the path away from intersections of
distinct hyperplanes.  In the single-interchange case the
unchanged length gives twisted braid conjugacy, as in
Theorem~11.3 of \cite{ZConcentration}.  For mirror interchanges apply the
same argument to the split shift.  Both simple reflections
are simultaneously left ascents or simultaneously left
descents since the shift commutes with reversal.  Let \(S\) be their product and let \(v'=SvS\)
denote the new split shift, of the same length as \(v\).
In the ascent case \(Sv=v'S\) is length additive on both
sides. In the descent case the two factorizations
\(v=S(Sv)\) and \(v'=(Sv)S\) are length additive, since the
two reflections commute. Each case gives a braid conjugacy.
It transports the indicated power in the unitary case,
since the conjugating braid is diagram stable.

All the conjugators act on the outer intervals only.
Consequently the same twisted braid conjugacies apply
after prefixing any inner probe \(h\).  Theorem~7.1 of \cite{ZConcentration}
and the invertible inner matrix in \eqref{rwt:calibrate}
give the equality of the actual relative polynomials.
For the split version of this inversion use the ordinary
symmetric-group character table at \((-1,1)\). For the
two boundary cases with nontrivial relative twists use
\(\pi_{m+b}\pi_m^{-1}\) at every step. In the unitary
case \(b=2\) this is \(\mathbf v^2\) by the last identity
of \cite[\S12.1]{ZConcentration}. The intermediate full
twists cancel in the nested intervals, leaving
\(\pi_n\pi_m^{-1}\). The identity choice needs no conjugation.

We now verify \eqref{rnr:factor}.  At a moving interval the
effective action on its positive difference roots is either
entirely positive or entirely negative in the destination
interval.  In the latter case remove the destination half
twist on the left.  This is length additive since all the
roots of its parabolic are left inversions.  These intervals
are disjoint, and the remaining word carries \(\theta(J)\)
to \(J\) by positive simple roots.  This argument uses the
action on roots, including the global minus sign of the
unitary diagram and the first-coordinate sign of twisted
type \(D\).  In particular it does not assume
\(\theta(J)=J\) in type \(D\) with \(m=0\).

To count the removals, the order inside an interval is
governed by the sign of the derivative with respect to the
phase.  In \eqref{ord:sines} there is one change of sign
along the half circle with the negative closing edge
included.  For \(b=1\) the closing edge alone gives the
removal.  In the split row of the table there are two sign
changes on the circle.  In the odd unitary row the global
minus sign cancels the alternating sign of the entries,
leaving one change on a half circle.  Equivalently extend
the derivative of the unsigned sine by negation at index
\(b\).  In the even unitary row the minus sign cancels
the shift by \(s\), so one compares the derivatives \(k_0\)
steps apart.  Each of the two sign changes is crossed by
\(k_0\) of these intervals, giving \(2k_0\) removals.
These prescriptions make sense also for \(r=1\), when
the recorded half twists are identities.

For a boundary full twist take \(a_j=2\) on each moving
block.  The quotient is \(\pi_n\pi_J^{-1}\).  It is a
positive relative gallery, since
\[
  \pi_n\pi_J^{-1}
    =(\Delta_J^{-1}\Delta_n)(\Delta_n\Delta_J^{-1}),
\]
and both factors are positive longest-element quotients
carrying the appropriate systems to one another.  Here
\(\Delta_J^2=\pi_J\), and the boundary parabolic is
diagram stable.  For the identity take all \(a_j=0\).

After the removals, a signed negative circuit induces
negative reversal within a block, a unitary circuit induces
negative reversal to the \(b\)-th power, and a split
circuit preserves order.  This gives \eqref{rnr:fold}
by the flag equations, as in Section~\ref{cab:section}.
For the signed Levi one may use the standard orthogonal
or symplectic group, where the moving factors are copies
of the general linear group on the isotropic blocks.

For a general central isogeny the same unipotent factors,
including their degrees and common Frobenius action, are
identified by \cite[Proposition~3.1 and Corollary~3.2]{ZConcentration}.
The inner labels and graph action
use the conventions of Section~\ref{c:steps}.
\end{proof}

\subsection{The parabolic correction for arbitrary inner rank}

Use \(\mathbf C\) of \eqref{rnr:factor} with coefficient
\(\mu\boxtimes\nu\), where \(\nu\vdash r\) labels the
folded factor \(H\).  Put \(N_r=\binom r2\) and
\[
           d_\nu=2N_r-A_\nu,\qquad C_\nu=d_\nu-a_\nu .
\]
Write \(X_{S,\widetilde T}\) for the character of \(S_r\)
with characteristic \(\prod_v s_{D_v}\).  Thus its value at
the identity is \(f(S,\widetilde T)\).

\begin{theorem}\label{rnr:cable}
For each pair \(\lambda,\mu\) with \(M_{\lambda\mu}>0\)
the actual multiplicity polynomial for \(\mathbf C\) is
\begin{equation}\label{rnr:transfer}
    M^\nu_{\lambda\mu}\,
       z^{I_{\lambda\mu}-a d_\nu}
       t^{J_{\lambda\mu}-a C_\nu}.
\end{equation}
If \(M_{\lambda\mu}=0\) all the multiplicities vanish.
For the remaining formulas suppose \(M_{\lambda\mu}>0\).
Except when both symbols have equal rows in type \(D\),
including the empty source in this exception, one has
\begin{equation}\label{rnr:LR}
 M^\nu_{\lambda\mu}
       =\frac1{u(S)}
            \sum_{\widetilde T\ \mathrm{admissible}}
                         L_\nu(S,\widetilde T).
\end{equation}

For the exception both groups are split, \(r\) is even,
and there is just one ordering of \(T\).
Write \(W_j=W(D_j)\), \(W_0=1\).  Let
\(\phi_\mu,\phi_\lambda\) be the principal-series Weyl
characters with the chosen labels, with \(1\) used at
the vacuum.  These characters keep the two members of
each pair distinct.  For \(\sigma\in S_r\) put
\(u_\sigma=\sigma\omega_r\) on one fixed moving block,
with \(\omega_r\) its order reversal.  Let \(g_\sigma\)
be the signed permutation on the outer coordinates given
by \(u_\sigma\) times the projection of \(\mathbf C\).
Set
\begin{equation}\label{rnr:exception}
\begin{aligned}
 E(\sigma)&=
 \begin{cases}
 \tfrac12 X_{S,T}(\sigma)
                   &\text{if some cycle has odd length},\\[2pt]
 \displaystyle\frac{(-1)^{I_{\lambda\mu}}}{|W_m|}
        \sum_{h\in W_m}\phi_\mu(h^{-1})\,
                        \phi_\lambda(h\oplus g_\sigma)
                   &\text{otherwise},
 \end{cases}\\
 M^\nu_{\lambda\mu}
     &=\frac{1}{r!}\sum_{\sigma\in S_r}
                          \chi_\nu(\sigma^{-1}) E(\sigma),
\end{aligned}
\end{equation}
where \(\chi_\nu\) is the symmetric-group character.
In particular the rule uses no arbitrary identification of the
two signs at different ranks.  The embeddings are the ones
on the ordered coordinates of the gallery.
\end{theorem}

If a positive word on the inner group and positive words
on the moving blocks are inserted before \(\mathbf C\), fold
the latter words into \(\mathbf U\) as in
Section~\ref{cab:section}.  Thus transport by a diagram
action reverses simple indices without reversing the order
of the letters.  Multiply \eqref{rnr:transfer} by the inner
polynomial at \(\mu\) and \(P_\nu(X_H(\mathbf U);z,t)\),
and sum over \(\mu,\nu\).  This is the actual output by
transitivity.  In particular at inner rank zero or one
in type \(A\) the shifts of Section~\ref{cab:section}
are now given by \eqref{rnr:formula} for its rotation
representatives.  For any alternative representatives
there with the same power relation, the conjugacy argument
of Lemma~\ref{cab:regular} identifies the calibrating
ordinary polynomials.

\begin{proof}[Proof of Theorem~\ref{rnr:cable}]
Under folding, the internal word of \eqref{rnr:factor}
is \(\Delta_r^a\), since a half twist is diagram stable.
For this word \(\nu\) occurs \(f^\nu\) times in bidegree
\((a d_\nu,a C_\nu)\).  This follows from
Lemma~8.2 of \cite{ZConcentration} for \(a=1\) and from the split
rational flags and Theorem~7.1 of \cite{ZConcentration} for even \(a\).
The field convention does not multiply this weight by \(b\).
Indeed a common power \(F^e\) corresponds to the \(e/b\)-th
power of the folded Frobenius over \(q^b\).
The actual transitivity of \cite[Proposition 7.19]{PDM}
and Theorem~\ref{rnr:block} give \eqref{rnr:transfer}
for some nonnegative multiplicities, with
\[
         M_{\lambda\mu}=\sum_\nu f^\nu M^\nu_{\lambda\mu}.
\]
In particular each \(M^\nu_{\lambda\mu}\) is the absolute
value of its relative Euler coefficient.  The same comparison
gives scalar action after a common power, by tensoring with
one eigenline in the folded factor.

For a permutation \(\sigma\in S_r\), take as local input
the Euler character of the torus of effective type \(\sigma\)
in \(H\).  Write \(V(\sigma)\) for the coefficient of
\(\lambda\) after relative induction with this input and
the given \(\mu\).  Then
\begin{equation}\label{rnr:sign}
 (-1)^{I_{\lambda\mu}} V(\sigma)
              =\sum_\nu M^\nu_{\lambda\mu}\chi_\nu(\sigma).
\end{equation}
In fact the unitary label sign on \(H\) is
\((-1)^{d_\nu}\) by Lemma~8.2 of \cite{ZConcentration}, and the
split label sign is one.  Thus the local sign is always
\((-1)^{a d_\nu}\), which combines with the degree in
\eqref{rnr:transfer} to give the common sign in
\eqref{rnr:sign}.

Each cycle of length \(l\) in \(\sigma\) gives a length
\(bl\) cycle in the global effective permutation on the
moving coordinates.  For signed types this cycle has
sign \((-1)^l\), since one circuit of the moving blocks
changes the coordinate signs once.  For this calculation
one may place the torus word on just one block.  In signed
types its permutation is \(u_\sigma=\sigma\omega_r\),
since the reversal is already present in the folded
negative circuit.

In type \(A\), transitivity and the invertible inner
character table give, up to the fixed source and target
signs, the coefficient of \(s_\lambda\) in
\[
                    s_\mu\prod_{l}p_{bl},
\]
where the product is over the cycles.  This uses the same
argument as Lemma~\ref{cab:virtual}, retaining the full
inner label.  A \(bl\)-hook moves a bead by \(l\) levels on
one runner.  In its sign, beads passed on that runner
give the ordinary ribbon sign there.  The remaining sign
is the change of the sorting permutation from increasing
position to runner order, with increasing level within
each runner.  This sign telescopes over all moves, leaving
a common sign times \(X_{S,T}(\sigma)\).  Indeed assigning
cycles to runners and using the skew Murnaghan--Nakayama
rule gives exactly this character, or equivalently one
can expand each skew Schur function by the ordinary
characteristic map.  At the identity \eqref{rnr:sign}
has positive left side, so the common sign there is
positive after its normalization.  This proves
\eqref{rnr:LR} in type \(A\).

\smallskip
\noindent\emph{The two kinds of signed cycles.}
We justify the Euler calculation for symbols, including
the even positive cycle lengths.  At Euler level the
parabolic in Lusztig induction can be changed by the
Mackey formula \cite{BMackey}, as recalled in
\cite[\S3.2]{DVV}.  The classical components satisfy its
hypotheses for all \(q\).  Thus we may install the
individual signed cycles successively, using their torus
characters.  Indeed the product torus and inner group are
the rational Levi on the indicated coordinates, and
transitivity through successive unions of coordinates
gives these operations.  To see the identification of
the rational data, first put the cycles on consecutive
sets by a signed relabeling.  Their Frobenius actions
then differ from the prescribed signed permutations at
most by a torus element in the lifts, removable by Lang's
theorem.  In type \(D\) an odd signed relabeling can
apply the graph involution.  We first work on the graph
invariants, with the orthogonal projection to these
invariants understood at the target.

On the space with basis ordered symbols use the map \(P\)
to unipotent characters given by forgetting order for
unequal rows, taking the sum of both characters at equal
rows of positive rank, and taking twice the vacuum at
rank zero in type \(D\).  There is no graph projection
or equal-row convention in \(B,C\).  For a negative
cycle of length \(d\) the operator before applying \(P\)
is the sum of moves \(x\mapsto y=x+d\) to a vacant site
in the opposite row, with sign
\begin{equation}\label{rnr:cohook}
       (-1)^{1-\delta+\#A_{<x}+\#B_{<y}},
\end{equation}
where \(A\) is the departure row.  This follows from
\cite[Theorems~4.1 and~5.1]{ZDegrees}.
In particular at equal source rows the two ordered
moves account for both characters or for twice the
vacuum, as required.  The two labels at an equal-row
target have identical coefficients.

For a positive cycle of length \(d\) the operator on
ordered symbols moves \(x\) to \(y=x+d\) in the same
row \(A\), with sign
\begin{equation}\label{rnr:hook}
                   (-1)^{\#A_{(x,y)}}.
\end{equation}
Here we need even \(d\), so we give the comparison
explicitly.  Use the rational Levi containing
\(\mathrm{GL}_d(q)\) and the remaining classical group.
On \(\mathrm{GL}_d\) the torus character has coefficients
the symmetric-group characters evaluated at a \(d\)-cycle.
The next operation is ordinary Harish--Chandra induction.
Use the Howlett--Lehrer comparison and the symbol
parametrization of Harish--Chandra series as in
\cite[\S3]{MalleAsai} and
\cite[Proposition 4.4.29]{GeckMalle}.  For a nondegenerate
cuspidal symbol the relative Weyl groups, writing \(j\)
for the size of the original bipartition, are
\[
     W(B_j)\times S_d\ \subset\ W(B_{j+d}),
\]
with the ordinary \(S_d\) on the added coordinates.
The bipartition is read from the two rows, subtracting
their respective staircases.  These descriptions also
cover a twisted inner torus of rank one as cuspidal
base in type \(D\).

For completeness, the characteristic of the resulting
operator on bipartitions is multiplication by
\(p_d(X)+p_d(Y)\).  In fact irreducibles of \(W(B_j)\)
are induced from the subgroups on the two sets of
coordinates with fixed signs of the diagonal characters,
with an ordinary Specht module on each set.  Thus
induction from two signed permutation groups multiplies
their two Schur functions in each alphabet.  On restriction
from \(W(B_d)\) to \(S_d\) the bipartition \((\alpha,\beta)\)
gives \(\operatorname{Ind}_{S_{|\alpha|}\times S_{|\beta|}}^{S_d}
(S^\alpha\boxtimes S^\beta)\) by the same induced model.
Its value at a \(d\)-cycle is zero if both parts are
nonempty, and the ordinary ribbon sign for a hook in
the one nonempty part, zero otherwise.  Induction in
stages now gives the stated multiplication.  This proves
\eqref{rnr:hook} for arbitrary \(d\) in these series.

For the principal split series of type \(D\) use the
same argument restricted from \(W(B_j)\) to \(W(D_j)\).
At \(j>0\) the restriction takes a bipartition to its
unordered label, or to the sum of the two constituents
when the partitions coincide, by the index-two restriction
rule.  This is exactly \(P\).  Restriction commutes with
the preceding induction by the single double coset
\[
 W(D_{j+d})\,\bigl(W(B_j)\times S_d\bigr)=W(B_{j+d}).
\]
At \(j=0\) there are two double cosets, giving the sum
of the two graph-conjugate inductions from \(S_d\).
This is twice the graph projection, exactly the factor
in \(P\) at the vacuum.  These arguments work also for
the trivial \(W(D_1)\) and for \(W(D_2)\) with its two
simple factors.  Thus \eqref{rnr:hook} has been proved
on the stated invariant space.

Projection on the graph invariants can be made at the
intermediate stages.  For positive cycles with nonempty
inner coordinates the simultaneous graph action is
implemented by the first sign change on those coordinates.
For a negative cycle either graph action is absorbed, as
in Theorem~11.3 of \cite{ZConcentration}.  This also shows that if a
negative cycle is present the separate coefficients on a
target pair agree, and the input can always be replaced
by its graph projection.  One can put a negative cycle
first when the source is the vacuum.  If there are only
positive cycles the same simultaneous action shows that
the projections suffice unless both end symbols have
equal rows, with the stated convention at rank zero.

\smallskip
\noindent\emph{Reduction to the runners.}
Read an ordered symbol first in row \(0\), then in row \(1\),
both in increasing position.  Let \(\zeta(S)\) be the sign
of the permutation from this order to runner order with
increasing levels, multiplied by
\((-1)^{\binom{|S_0|}{2}}\), where \(S_0\) is row \(0\).
For a cycle of length \(l\) of \(\sigma\) the corresponding
move is by \(l\) levels along one runner, for both
\eqref{rnr:cohook} and \eqref{rnr:hook}.  If \(S'\) is the
result of the move, its sign equals
\[
        (-1)^{(1-\delta)l}\zeta(S)\zeta(S')
                  (-1)^{\#\text{ beads passed on that runner}} .
\]
Indeed the two sorting signs compare the number passed
in row order with the number passed in runner order.
For an odd \(l\), departing from row \(0\) passes
\(\#A_{>x}+\#B_{<y}\) in row order.  Its parity differs
from \(\#A_{<x}+\#B_{<y}\) by \(|S_0|-1\) modulo two.
For departure from row \(1\) the difference is \(|S_0|\).
These are precisely the changes of
\(\binom{|S_0|}{2}\) modulo two.  For even \(l\) there
is no change of row and \eqref{rnr:hook} already uses
the row order.

Consequently the projected Euler coefficient at the two
fixed labels is
\[
   \frac{1}{u(S)}
    \sum_{\widetilde T\ \mathrm{admissible}}
        (-1)^{(1-\delta)r}\zeta(S)\zeta(\widetilde T)
                                   X_{S,\widetilde T}(\sigma).
\]
Here \(P(S)\) is \(u(S)\) times the graph projection of
the chosen source character.  At a positive-rank target
each label of a sum has coefficient one.
For each admissible \(\widetilde T\) the displayed sign
is \((-1)^{I_{\lambda\mu}}\).  To see this take a chain
of unit moves along its runners.  There are no skipped
beads on any runner, and its sign is the product of the
one-step degree signs by \eqref{rnr:cohook}.  The chain
has actual degree \(I_{\lambda\mu}\) by
Theorem~\ref{rnr:block}.  Comparing with \eqref{rnr:sign}
proves \eqref{rnr:LR} and the odd-cycle line of
\eqref{rnr:exception}.

Finally suppose both end symbols have equal rows and
all the cycles of \(\sigma\) have even length.
Every signed cycle on the outer coordinates is positive.
Conjugate \(g_\sigma\) to an ordinary permutation \(v\)
by a signed permutation on those coordinates alone.
Use the rational Levi with factor \(\mathrm{GL}_{br}(q)\)
and its torus of type \(v\).  Both labels are in the
principal series.  In the standard embedding the
Howlett--Lehrer comparison gives the coefficient
\[
     \frac1{|W_m|}\sum_{h\in W_m}
                 \phi_\mu(h^{-1})\phi_\lambda(h\oplus v).
\]
Indeed restriction to \(W_m\times S_{br}\) followed by
evaluation of its second character at \(v\) gives this
expression.  At the vacuum it is ordinary evaluation.
If the signed conjugator is odd it induces the graph
action on the target, and fixes the source coordinates.
On principal-series characters this action is conjugation
on the Weyl group, by the action on rational flags.
Undoing the conjugation therefore replaces \(v\) by
\(g_\sigma\) in the expression, including the case of a
split signed conjugacy class.  Equation~\eqref{rnr:sign}
and character orthogonality now give
\eqref{rnr:exception}.
\end{proof}

We fix the labeling at the equal-row symbols.
For a partition \(\alpha\vdash j>0\) realize the
\(W(B_{2j})\)-module of bipartition \((\alpha,\alpha)\)
as the sum over \(j\)-subsets \(A\) of the coordinate
set of
\[
                  S^\alpha(A)\otimes S^\alpha(A^c).
\]
Use Specht modules on the indicated sets, transported by
permutations.  Coordinate signs act by their product on
\(A^c\).  The exchange \(J_\alpha\) sends the summand
to that for \(A^c\) by interchanging the tensor factors.
It commutes with the even signed group, and anticommutes
with the elements of odd sign parity.  Its eigenspaces
are the two irreducibles by the index-two restriction
rule.  We use their eigenvalues to label the two signs.
Write \(\Delta_\alpha(w)=\operatorname{Tr}(wJ_\alpha)\)
for their character difference.

Denote the eigenvalue for a label \(\lambda\) by
\(\varepsilon_\lambda\), and use sign \(+1\) at the vacuum.

\begin{corollary}\label{rnr:squares}
In the exceptional case of Theorem~\ref{rnr:cable}, assume
\(M_{\lambda\mu}>0\).  Read one common row at each end as
the beta-set of a partition, giving \(\gamma\) at the source
and \(\xi\) at the target.  Take the ordinary \(b\) runners
of these single rows.  Let \(Y\) be the product of their
skew Schur functions, and let \(\vartheta\) be the product
of the two sorting signs from increasing position to
runner order. Each step changes the signed difference
of row lengths by two in absolute value. Since that
difference starts and ends at zero, \(r\) is even.
Put \(s=r/2\). With the signs just fixed we have
\begin{equation}\label{rnr:square}
      M^\nu_{\lambda\mu}=
       [s_\nu]\,\frac{Y^2+
        \varepsilon_\mu\varepsilon_\lambda
               (-1)^{(b+1)s}\vartheta\,\psi_2(Y)}{2},
       \qquad \psi_2(p_i)=p_{2i}.
\end{equation}
\end{corollary}
\begin{proof}
Each ordinary runner occurs twice among the signed runners
because both rows are equal.  Thus \(Y\) has degree \(s\)
and \(X_{S,T}\) has characteristic \(Y^2\).  Also
\(I_{\lambda\mu}\equiv s\pmod2\).  Indeed perform a chain
on the single row and duplicate each step immediately on
the other row, moving across rows both times.  Both moves
are legal.  In \eqref{rnr:cohook} the first count below
\(x\) is unchanged and the second count below \(y\)
decreases by one, so the degree sum of the two moves is odd.

The trace \(\Delta_\alpha(w)\) can be nonzero only when every cycle of \(w\)
is positive and of even length.  For a contributing
summand membership in \(A\) alternates along each cycle.
The trace of the two Specht maps composed with the
interchange is the trace of the squared permutation on
one set.  If one cycle is negative the two alternating
choices on it give opposite signs.  Thus for positive
cycles of lengths \(2\kappa_i\) the answer is
\[
      \Delta_\alpha(w)=
            \sigma_w 2^{\ell(\kappa)}\chi_\alpha(\kappa),
\]
where \(\sigma_w\) is the product of the coordinate signs
on either alternating choice on every cycle.
For \(\sigma\) of type \(2\zeta\) the permutation
\(g_\sigma\) has cycle lengths \(2b\zeta_i\), and
\(\sigma_{g_\sigma}=(-1)^{bs}\).  In fact one edge
in every circuit of \(b\) blocks is negative.  At odd
\(b\) exactly half the negative edges are selected and
at even \(b\) either all or none on each cycle.

Subtract the graph average from the all-even line of
\eqref{rnr:exception}.  For \(m>0\), write each character
as half the sum of the two characters plus half its signed
difference.  The two mixed terms vanish by conjugating
\(h\) by the first sign change.  The correction is
\[
 \frac{(-1)^s\varepsilon_\mu\varepsilon_\lambda}{4|W_m|}
       \sum_{h\in W_m}\Delta_\gamma(h^{-1})
                        \Delta_\xi(h\oplus g_\sigma).
\]
Write \(z_\kappa\) for the centralizer order in the
symmetric group of cycle type \(\kappa\).  The number of
\(h\) of positive type \(2\kappa\) is
\(2|W_m|/(2^{2\ell(\kappa)}z_\kappa)\), by counting
the underlying permutations and the even sign assignments
on each cycle.  The two signs from \(h\) cancel.
Hence, with \(b\zeta\) denoting multiplication of every
part by \(b\), the correction equals
\[
 \varepsilon_\mu\varepsilon_\lambda
 (-1)^{(b+1)s}2^{\ell(\zeta)-1}
     \sum_\kappa\frac{\chi_\gamma(\kappa)
                       \chi_\xi(\kappa\cup b\zeta)}{z_\kappa}
  =\varepsilon_\mu\varepsilon_\lambda
 (-1)^{(b+1)s}2^{\ell(\zeta)-1}\chi_{\xi/\gamma}(b\zeta).
\]
At \(m=0\) this expression follows directly by using
only the target half-difference.  The single-row ribbon
calculation gives \(\chi_{\xi/\gamma}(b\zeta)
=\vartheta\chi_Y(\zeta)\), where \(\chi_Y\) has
characteristic \(Y\).  Finally \(\psi_2(Y)\) has
character values \(2^{\ell(\zeta)}\chi_Y(\zeta)\)
at \(2\zeta\) and zero elsewhere by the power-sum
expansion.  Adding back the graph average proves
\eqref{rnr:square}.
\end{proof}

\begin{example}
For the first block of Example~\ref{rnr:exD}, namely
\(D_2\), \(b=1,r=2\), write \(s\) for the coordinate
interchange and \(s'\) for the other simple reflection.
Then \(\mathbf B=ss'\) and \(\mathbf C=s'\), with
\(H=\mathrm{GU}_2(q)\).  At the two degenerate labels the
calibration is \((I,J)=(3,2)\).  For
\(\phi_\lambda(s)=1,\ \phi_\lambda(s')=-1\),
\eqref{rnr:exception} gives the values \(1,1\) on the
identity and transposition.  For the other label they
are \(1,-1\).  Thus the first receives just the local
label \((2)\) with shift \((1,0)\), and the second just
\((1,1)\) with shift \((2,2)\).  Averaging the two target
labels alone would miss both individual answers.
\end{example}

\section{A generic-degree formula for the two gradings}\label{ang:section}

We now evaluate \eqref{ang:craven} on the generic degrees
of the labels at the two ends of a repeated block. For
the parabolic variant the calculation also determines
the sign of the correction from the moving factor.
Throughout this section \(t\) denotes the real parameter
of Section~\ref{c:angles}, independently of the polynomial
variables used earlier.

Use the following fractions on the indicated blocks, with
\(b\) the common cycle length.
\[
 \begin{array}{c|ccccc}
 & B,C,D,{}^2D & \mathrm{GL} & \mathrm{GU},\ b\text{ odd}
 & \mathrm{GU},\ 4\mid b
 & \mathrm{GU},\ b\equiv2\pmod4,\ \text{square}\\
 \midrule
 t &1/(2b)&1/b&1/(2b)&1/b&2/b
 \end{array}
\]
The identity choice for unitary \(b=2\) has \(t=0\).
Write \(P_\lambda(X)\) for the generic degree of the target
label and \(P_\mu(X)\) for that of the source in its own group.
These polynomials include neither a group-order ratio nor a
cohomological shift. For the folded factor \(H\) of
\eqref{rnr:fold} write \(P_\nu^H(Y)\) for the degree polynomial
with field parameter \(Y=q^b\).

\begin{theorem}\label{ang:main}
Take one block of equal cycles with fixed choice of
elementary word. Consider a nonzero relative multiplicity
space of Theorem~\ref{rnr:block} or Theorem~\ref{rnr:cable},
before inserting any further local galleries.
Let \(L\) be the length of its relative word and \((i,j)\)
its compact bidegree. Set
\[
 P(X)=
 \begin{cases}
 P_\lambda(X)/P_\mu(X)&\text{for the repeated elementary word},\\
 P_\lambda(X)/(P_\mu(X)P_\nu^H(X^b))
                  &\text{for the word \(\mathbf C\) of \eqref{rnr:factor}}.
 \end{cases}
\]
Then
\begin{equation}\label{ang:answer}
           2L-i=\pi_t(P),\qquad
           2L-j=2t\big(a(P)+A(P)\big).
\end{equation}
In particular the right sides are the ordinary cohomological
degree and weight for the dual pair of labels.
\end{theorem}

The comparison with the degree proposed in
\cite[Conjecture~1.3]{CravenII} uses ordinary cohomology.
The theorem specifies the relative words, the coefficient
systems and the constituent pairs for which the calculation
applies. The source can have arbitrary inner rank, including
when its label admits a further hook or cohook removal.

\begin{proof}
First take just one elementary step and put \(n=m+b\).
Write \(\Delta\) on an invariant for its value at the target
minus its value at the source. Then
\[
         L=2t\Delta N,\qquad
         j=2t\Delta(2N-a-A).
\]
For clarity, \(N_h=h(h-1+\delta)\) in the signed types and
\(N_h=\binom h2\) in type \(A\). The length follows from
\eqref{rwt:power} in the signed and unitary cases and from
\eqref{rnr:split} and the size-one convention in split
linear type. In type \(A\), \(2N-a-A\) is \(N\) plus
the content sum and the added contents are
\(x-k+1,\ldots,x+b-k\). Hence its increase is
\(b(m+y-k)\). On a signed symbol of \(2k+\delta\)
entries the degree product in Section~\ref{c:labels}
gives \(\Delta(a+A)=2b(m+k-x+\delta-1)\), since each
pair containing the moved entry adds \(b\) to the sum
of its two extremal exponents. Thus
\(\Delta(2N-a-A)=2b(m+y-k)\) there. The single-step
weights of Section~\ref{c:steps} give the asserted \(j\).
This proves the weight identity. For the degree identity
it suffices to show
\begin{equation}\label{ang:psi}
  i-j=\psi_t(P),\qquad
  \psi_t(P)=t(a(P)+A(P))-\phi_t(P).
\end{equation}
This function is additive on products and vanishes on
nonzero constants.

Write \(\{z\}=z-\lfloor z\rfloor\). For \(R\ge1\) and
\(e=0,1\),
\begin{equation}\label{ang:factor}
 \begin{aligned}
 \psi_t(X^R-(-1)^e)&=\{tR+e/2\}-1/2,\\
 \psi_t(X^s)&=2ts .
 \end{aligned}
\end{equation}
Indeed for \(e=0\) the arguments contribute \(\lfloor tR\rfloor\)
and the root \(1\) adds a half. For \(e=1\) the arguments
contribute \(\lfloor tR+1/2\rfloor\) without an endpoint at
one. The first line also holds for \(R=0,e=1\), the factor 2.

\smallskip
\noindent\emph{The two linear groups.}
Let \(\epsilon=0\) in split type and \(\epsilon=1\) in unitary
type, and set \(p_l=X^l-(-1)^{\epsilon l}\) and
\(\omega=t+\epsilon/2\). For a beta-set \(S\) of fixed size
\(k\) and rank \(m\) the hook product in Section~\ref{c:labels}
has the form, up to a nonzero constant,
\begin{equation}\label{ang:typeA}
  X^{-\binom k3}
   \frac{\prod_{l=1}^{m}p_l}
        {\prod_{x\in S}\prod_{l=1}^{x}p_l}
   \prod_{\substack{x,z\in S\\x>z}} X^z p_{x-z}.
\end{equation}
For the denominator, the hook lengths in the row with bead
\(x\) are the differences from the vacancies below \(x\).
Indeed the vacancy belonging to column \(j\) is
\(k+j-1-\lambda'_j\), and subtraction gives the hook length
at that box. These integers are distinct, outside the beta-set
by the two cases \(i\le\lambda'_j\) and \(i>\lambda'_j\),
and their count in the row is \(x-\#S_{<x}\).
Removing the occupied differences gives the product of
\(p_{x-z}\). In decreasing order \(x_1>\cdots>x_k\) one
has \(\sum_{j}(j-1)x_j=n(\lambda)+\binom k3\), proving
the power of \(X\).

By \eqref{ang:factor} the contribution of \(p_l\) is
\(\{\omega l\}-1/2\), periodic of period \(b\). Indeed
\(\omega b\) is integral and coprime to \(b\) in all the
listed cases, including the two choices at \(b=2\).
Thus the two strings of \(b\) new factors in the numerator
and denominator of \eqref{ang:typeA} cancel under \(\psi_t\).
For each bead \(z\ne x\) the remaining pair contributes
the change of
\[
              2t\min(x,z)+\{\omega|x-z|\}-1/2
\]
as \(x\) goes to \(y=x+b\). This is zero for \(z<x\)
and \(2tb\) for \(z>y\). If \(z=x+h\), \(0<h<b\), it is
\[
        2th+1-2\{\omega h\}
               =2\lfloor\omega h\rfloor+1-\epsilon h ,
\]
since \(\omega h\) is not integral. This is one in split
type and is the summand of \eqref{godd:unified} in unitary
type. For the identity choice \(b=2\) the sole possible
interior contribution is zero, so \(\psi_0(P)=0\).
Equivalently \(\pi_0(P)=m_1(P)/2=0\) on this step.
We have thus obtained \eqref{ang:psi} in both cases.

\smallskip
\noindent\emph{The signed groups.}
Use the symbol product of Section~\ref{c:labels}
at fixed row-size sum. The rank and
entry factorials use \(X^{2l}-1\), with contribution
\(\{l/b\}-1/2\), again periodic of period \(b\).
In type \(D\) the rank factor has an extra divisor
\(X^m+\sigma\) for \(m>0\), with \(\sigma=1\) in the split
case and \(-1\) in the twisted case. The target divisor
\(X^{m+b}-\sigma\) has exactly the same contribution, since
\(tb=1/2\) and the sign switches. At \(m=0\) there is no
initial divisor and the target divisor \(X^b-1\) contributes
zero. The normalizing power of \(X\) is unchanged, and
any constant for a degenerate symbol has contribution zero.

For a second entry \(z\) let \(e=0\) when it starts on the
same row as \(x\), and \(e=1\) otherwise. Its pair with \(x\)
contributes
\[
         2t\min(x,z)+\{t|x-z|+e/2\}-1/2 .
\]
The move replaces \(x,e\) by \(y,1-e\). For \(z\le x\)
the change is zero and for \(z\ge y\) it is one. At
\(z=x\) the second entry must start in the other row, and
at \(z=y\) it must start in the source row. Both assertions
respect the constant factor 2 in \eqref{ang:factor}. At
\(z=x+h\), \(0<h<b\), the change is
\[
          2th+\{-th+e/2\}-\{th+e/2\}=1-e,
\]
because \(0<th<1/2\). Summing gives precisely
\(\#A_{>x}+\#B_{>y}\) when \(A\) is the source row.
This proves \eqref{ang:psi} for all the signed steps.

For a repeated block, add the identities along any path.
The lengths add, the degrees and weights add by transitivity,
and all intermediate degree polynomials cancel in the
quotient. By Theorem~\ref{rnr:block} this gives the asserted
pair independently of the path.

\smallskip
\noindent\emph{The folded factor.}
Let \(a\) be the number of internal half twists in
\eqref{rnr:factor}, so \(a=2bt\). Write \(N_r=\binom r2\).
Passing to \(\mathbf C\) subtracts \(aN_r\) from the length,
\(a d_\nu\) from the degree and \(a C_\nu\) from the weight,
by \eqref{rnr:transfer}. Hence it subtracts \(a A_\nu\)
from \(2L-i\) and \(a(a_\nu+A_\nu)\) from \(2L-j\).
For \(Q=P_\nu^H\) one has
\[
  \pi_t(Q(X^b))=\pi_{bt}(Q),\qquad
  a(Q(X^b))+A(Q(X^b))=b(a_\nu+A_\nu).
\]
The first identity follows by multiplying arguments by \(b\),
with the same multiplicity at \(1\), and by scaling the two
degree invariants. We verify \(\pi_{a/2}(Q)=a A_\nu\).
When \(a=0,2,4\) the folded group is split, \(Q(1)\ne0\)
by the hook formula, and there are \(a/2\) complete turns
in the argument count. Thus \(\phi_{a/2}(Q)=(a/2)(A_\nu-a_\nu)\).
When \(a=1\) the folded group is unitary and \(Q(-1)\ne0\)
by the same hook formula with sign changed. Nonreal roots
come in conjugate pairs and the root at \(1\) is counted
with half multiplicity. Again
\(\phi_{1/2}(Q)=(A_\nu-a_\nu)/2\).
These are exactly the required corrections.

Finally the relative covering gallery is smooth of dimension
\(L\) by Section~\ref{c:gallery}. Poincar\'e duality and the
finite-group isotypic projections put the dual occurrence in
ordinary bidegree \((2L-i,2L-j)\).
\end{proof}

\begin{example}
For a unitary cycle of size three starting from rank zero,
the hook \((2,1)\) has generic degree \(P=X(X-1)\), with
\(a(P)=1\), \(A(P)=2\). Here \(t=1/6\), \(L=1\), and
\(\phi_t(P)=1/2\). Formula~\eqref{ang:answer} gives
\((i,j)=(1,1)\). For the signed step of size two from the
vacuum of type \(B\) to its rank-two cuspidal label,
\(P=X(X-1)^2/2\), \(t=1/4\), \(L=2\), and
\(\phi_t(P)=1\). Now \((i,j)=(2,2)\).
Both calculations require the half multiplicity at \(1\).
\end{example}

\begin{example}[A denominator with a genuine pole]
In split linear type take \(b=1\), \(m=1\), \(r=3\),
\(\mu=(1)\), \(\nu=(2,1)\) and \(\lambda=(2,2)\).
The branching coefficient is one by the single-box rule.
Here \(L=6\) and \(t=1\). The generic degrees give
\[
 P_\lambda=X^2(X^2+1),\qquad P_\nu^H=X(X+1),\qquad
 P=\frac{X(X^2+1)}{X+1}.
\]
Over the full turn the nonzero zeros are \(\pm\mathrm i\),
and the only pole is \(-1\). Thus \(a(P)=1,\ A(P)=2\) and
\(\phi_1(P)=2-1=1\). The result is \(i=12-4=8\) and
\(j=12-6=6\). Equivalently the occurrence before folding
has bidegree \((16,12)\) and the internal full twist
subtracts \((8,6)\).
\end{example}

\begin{proof}[Proof of Theorem~\ref{mainC}]
For the first part, Theorem~\ref{rnr:block} gives
both the multiplicity and the bidegree before removing
the internal turns. Lemma~\ref{rnr:angular} identifies
the moving factor and gives the factorization of the word.
Theorem~\ref{rnr:cable} calculates each individual
multiplicity after the removal, including the two orders
of the rows and the exceptional pair of equal-row symbols.
Theorem~\ref{ang:main} evaluates the two gradings in both
cases. For the second part use \eqref{prop:overlap} and
Theorem~\ref{border:main}. For each difference \(2k\),
the coefficient of \(u^k\) in \(\Phi_A^+-\Phi_A^-\) is
twice the number of ordered pairs of copies of opposite
parity with that difference. The product in
Theorem~\ref{shellII:both} therefore gives all the
individual increments, including the coefficient at zero.
At \(u=1\) their sum is the defect used in the statement.
\end{proof}

\end{document}